\documentclass[a4paper,12pt,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=132mm,textheight=198mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{22,45,70}
\definecolor{sea}{RGB}{3,90,97}
\definecolor{rust}{RGB}{157,60,20}
\hypersetup{pdftitle={Tracial compatibility and rigidity of three projective measurements},pdfauthor={David Ganz},pdfsubject={Joint measurements, tracial overlap and higher-order unbiasedness},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\wt}{\Delta_k}
\newcommand{\score}{L_P}
\newcommand{\sbody}{\mathcal U}
\newcommand{\vbody}{\mathcal V}
\newcommand{\dbody}{\mathcal D}

\newcommand{\res}{\operatorname*{Res}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\eps}{\varepsilon}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\hc}{d_{\mathrm H}}
\title{\vspace{-1.7em}\color{ink}Tracial compatibility and rigidity of three projective measurements}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
Given three projective measurements, maximize their weighted tracial overlap with the marginals of a single joint measurement. We prove a polynomial lower bound for this score in every von Neumann algebra with a faithful normal tracial state. Equality at one positive weight is equivalent to the higher-order unbiasedness identities. The excess controls the square of the largest tracial cycle error, with a factor given by the squared product of the two smaller weights. A reverse estimate is linear in that error. Both powers are necessary even for two outcomes.

The proof completes a square around a two-measurement resolvent polynomial and controls its interaction with a nonscalar optimal majorant. For any number of settings we also construct a single nearby tuple of positive operator valued measurements that realizes every prescribed marginal in two model compatibility regions. The construction is Lipschitz in tracial norm and its Hausdorff errors are independent of the dimension. We derive a strict tracial gap for three outcomes and characterize approach to the polynomial bound in matrices by realization in a tracial matrix ultraproduct.
\end{abstract}

\section{Introduction}
\label{sec:intro}

A source chooses one of three projective measurements, samples a label with probability proportional to its rank, and hands the receiver the normalized projection for that label. The receiver must measure before learning which of the three measurements was chosen. How small can the optimal probability of guessing the label be? Does near minimality constrain the relative position of the projections when their ranks can grow?

In the tracial formulation of this problem the optimizing receiver has a particularly simple description. Its outputs are strings of guesses, one for each possible setting. The three resulting measurements are marginals of a common measurement. Each string is scored against a weighted sum of three projections. Taking the largest norm among the selected sums gives an immediate upper bound. The measurement must, however, allocate the identity among all the strings. A single favorable eigendirection may account for very little of the total score.

We show that a polynomial value known from the selected-sum problem is a lower bound even after this restriction. A scalar dual variable, which suffices for comparing the largest norms, has to be replaced by an operator. Controlling the interaction of that operator with fluctuations of two projections is the central step. We obtain a rigidity estimate for the projections themselves, including when the algebra is not a matrix algebra.

\subsection{One measurement for several guesses}

Let $\M$ be a von Neumann algebra with faithful normal tracial state $\tau$. We write $I$ for the identity and use
\[
 \|X\|_2=\tau(X^*X)^{1/2},\qquad \|X\|=\|X\|_{\rm op}.
\]
In a full matrix algebra $\tau$ is normalized trace. In a direct sum we specify the state. All assertions about order use the ordinary positive cone in $\M$.

Fix integers $k,n\ge2$. The rows $P_i=(P_{ia})_{a=1}^n$ are projective measurements, so the entries are orthogonal projections with sum $I$. We allow zero projections. Write $[k]=\{1,\dots,k\}$ and
\[
 \wt=\{w\in[0,1]^k:\textstyle\sum_iw_i=1\},
 \qquad p=1/n.
\]
For $s\in[n]^k$ put
\[
 S_s(w)=\sum_i w_iP_{i,s_i}.
\]
A parent $G$ is a family of positive operators $G_s$ with sum $I$, an example of a positive operator valued measurement (POVM). Its marginals and its row scores are
\begin{equation}\label{eq:marg}
 M_{ia}(G)=\sum_{s:s_i=a}G_s,\qquad
 \ell_i(G)=\sum_a\tau(P_{ia}M_{ia}(G)).
\end{equation}
The trace of a product of positive operators is nonnegative. Moreover $0\le M_{ia}\le I$, so $\ell_i(G)\in[0,1]$. Define
\begin{equation}\label{eq:score}
 L_P(w)=\max_G w\cdot\ell(G)
       =\max_G\sum_s\tau(S_s(w)G_s).
\end{equation}
Every effect and parent in the paper belongs to the algebra in question. Section~\ref{sec:dual} proves attainment and gives a bounded dual optimizer.

In matrices the source described above sends $P_{ia}/\Tr P_{ia}$ with probability $w_i\tau(P_{ia})$, omitting all zero probability events. Formula~\eqref{eq:score} is exactly its optimal guessing probability with only a classical record retained. In a tracial algebra one uses the normal state $T\mapsto \tau(P_{ia}T)/\tau(P_{ia})$. Any decoder with finitely many classical records can be converted to the string form by sampling a guess for each possible question conditional on its record, then summing over records. This operation preserves every marginal guess probability.

\subsection{The scalar value and the relations}

Use the polynomial and root
\begin{equation}\label{eq:poly}
 \mu_A(z)=\prod_{i\in A}(1-pw_i\partial_z)z^n,\qquad
 \lambda(w)=\max\{z\in\R:\mu_{[k]}(z)=0\}.
\end{equation}
The product denotes composition of commuting differential operators. All roots are real and nonnegative. The largest root of $\mu_{[k]}$ is simple, including at boundary weights. We give the elementary facts needed about these polynomials in Section~\ref{sec:poly}.

Fix a string and abbreviate its selected projections to $P_i$. For $B\subseteq[k]$ let $W_B$ be the sum over the $|B|!$ orderings of $B$ of the product of its letters in that order, with $W_\varnothing=I$. The defect is
\begin{align}
 E_{i,B}&=P_i W_B P_i-|B|!\,p^{|B|}P_i,
       \qquad B\subseteq[k]\setminus\{i\},\label{eq:cycle}\\
 e(P)&=\max_{s,i,B}\|E_{i,B}\|_2.\label{eq:def}
\end{align}
The use of all strings in the maximum includes every possible choice of the starting projection. We call the tuple unbiased of order $k$ when these relations vanish. This is the algebraic convention of Designolle and Farkas \cite{df} in its cycle form, as used in \cite{selected}. The identities for subsets are included explicitly. For three measurements the nontrivial equations are
\begin{equation}\label{eq:three}
 XYX=pX,\qquad X(YZ+ZY)X=2p^2X
\end{equation}
for all choices of outcomes and all orders of the different rows. They impose no prior rank hypothesis.

\begin{theorem}[One direction detects all relations]\label{th:main}
For $k=3$ let $u,v$ be the two smaller weights in $w$, counting multiplicity. There are positive constants $c_n,C_n$ depending only on $n$ such that
\begin{equation}\label{eq:main}
 c_n(uv)^2 e(P)^2\le L_P(w)-\lambda(w)\le C_ne(P).
\end{equation}
For positive weights equality $L_P(w)=\lambda(w)$ holds if and only if $P$ is unbiased of order three. In this case equality holds at every weight. For binary outcomes even at equal weights the lower power cannot be decreased and the upper power cannot be increased in dimension-independent bounds.
\end{theorem}

The factor $uv$ records loss of information on approach to a face of the weight simplex. No claim of optimal dependence on the weights is made. The two powers of $e(P)$ describe different phenomena. Perturbing the angles in a single qubit produces first-order variation of the score. Mixing a fixed bad block into a good tuple gives second-order variation when measured against the tracial $2$-norm.

For equal weights and three settings, $\lambda=(1+c)/3$ with $c$ the largest root of
\[
 c^3-3pc-2p^2=0.
\]
Theorem~\ref{th:main} characterizes attainment of this lower bound. It need not be the infimum at every outcome number. We exhibit models attaining the bound for all orders of real Hadamard matrices and give a strictly positive gap for three outcomes.

\subsection{Changing a tuple once for all directions}

A second result concerns operator constraints on the marginals. Write $A$ for a tuple of POVMs, with no projectivity assumption. Define
\begin{align*}
 \vbody(A)&=\{x\in[0,1]^k:\exists G,\ 
          M_{ia}(G)\ge x_i A_{ia}\ \forall i,a\},\\
 \dbody(A)&=\{r\in[0,1]^k:\exists G,\ 
 M_{ia}(G)=r_i A_{ia}+(1-r_i)pI\ \forall i,a\}.
\end{align*}
We call these the generalized and uniform white-noise regions. In the first, when $x_i<1$, dividing the positive difference by $1-x_i$ gives a noise POVM. In the second, the added measurement is fixed, including when the ranks of the input projections differ.

Put $\chi(r)=p\id+(1-p)r$, with $\id$ the vector of ones. The two model regions are
\begin{align}
 \vbody_*&=\{x\in[0,1]^k:w\cdot x\le\lambda(w)
                        \text{ for all }w\in\wt\},\label{eq:models}\\
 \dbody_*&=\{r\in[0,1]^k:\chi(r)\in\vbody_*\}.\nonumber
\end{align}
Use the maximum of individual tracial $2$-norms for the distance between tuples, denoted $d_2$, and the supremum norm for Hausdorff distance $\hc$ in the output cubes.

\begin{theorem}[Simultaneous realization]\label{th:repair}
For each $k,n$ there is a map $P\mapsto A(P)$ from projective tuples to POVM tuples in the same algebra, Lipschitz for $d_2$ with constant depending only on $k,n$, such that
\begin{gather}
 d_2(A(P),P)\le C_{k,n}e(P),\qquad
 \vbody_*\subseteq \vbody(A(P)),\quad
 \dbody_*\subseteq \dbody(A(P)),\label{eq:repair}\\
 \hc(\vbody(A(P)),\vbody_*)+
 \hc(\dbody(A(P)),\dbody_*)\le C_{k,n}e(P).\label{eq:haus}
\end{gather}
For all $k,n$ one also has
\begin{equation}\label{eq:upper}
 \sup_{w\in\wt}|L_P(w)-\lambda(w)|\le C_{k,n}e(P).
\end{equation}
The formulas for the map commute with unital $*$-homomorphisms. In particular they respect direct sums.
\end{theorem}

The parents can depend on the desired visibility vector. The point is that the \emph{input tuple} $A(P)$ is the same for the whole collection, including the two different kinds of noise. The output of the map may fail to be projective. An exact parent for a white-noise vector of $A(P)$ supplies an approximate white-noise parent for $P$ in $2$-norm. Even very small $2$-norm errors alone do not give the corresponding operator inequalities for $P$.

For three settings, Theorems~\ref{th:main} and~\ref{th:repair} give the following consequence. Suppose a single score at some positive $w$ lies within $\eps$ of its polynomial value. After changing the tuple by at most $C_n\sqrt\eps/(uv)$ one realizes both model regions, with errors of this order in the outer approximation as well. Moreover all the scores of the original tuple lie within $C_n\sqrt\eps/(uv)$ of their respective polynomial values.

\subsection{Two kinds of comparison}

The tracial overlap body of the original projections is
\begin{equation}\label{eq:ubody}
 \sbody(P)=\{x\in[0,1]^k:\exists G,\ \ell_i(G)\ge x_i\ \forall i\}.
\end{equation}
Since the projections have total trace one in each row,
\[
 \vbody(P)\subseteq\sbody(P),\qquad
 \chi(\dbody(P))\subseteq\sbody(P).
\]
For three rows the first theorem implies $\vbody_*\subseteq\sbody(P)$ for the original tuple, by convex separation. For any number of rows the second theorem gives exact inclusions for the two physical regions of the changed tuple. The quantifiers differ. We shall give a direct sum example where the physical regions of the original tuple are determined by a summand of arbitrarily small trace and the overlap body is governed by the remaining summands.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},box/.style={draw=ink,rounded corners=2pt,align=center,inner sep=6pt},>=Stealth]
\node[box] (score) at (0,0) {One positive weight, $k=3$\\score excess $\delta$};
\node[box] (def) at (6,0) {All cycle errors\\$e(P)$};
\node[box] (all) at (0,-2.55) {Original tuple\\all score errors};
\node[box] (fix) at (6,-2.55) {One nearby tuple\\exact target marginals};
\draw[->,thick,sea] (score)--node[above]{$O_{n,w}(\sqrt\delta)$}(def);
\draw[->,thick,sea] (def)--node[right]{$O_{k,n}(e)$}(fix);
\draw[->,thick,sea] (def.south west)--node[pos=.57,above,sloped]{$O_{k,n}(e)$}(all.north east);
\end{tikzpicture}
\caption{The horizontal implication uses the three-setting estimate. Both downward implications apply to arbitrary $k$.}
\label{fig:imp}
\end{figure}

\subsection{Proof outline}
Sections~\ref{sec:dual}--\ref{sec:recovery} develop the lower estimate. We omit one setting and compare the inverse of the remaining slack with an explicit word polynomial. The usual quadratic remainder in inversion controls an operator-valued fluctuation that otherwise has no definite sign.

Sections~\ref{sec:words}--\ref{sec:outer} treat arbitrary numbers of settings. A signed family of parent candidates has exact marginals. Its differences from positive operators lie in a fixed finite-dimensional space of formal word combinations. A single positive operator bounds all these differences in order. Adding it in equal portions, then applying one congruence, changes the target measurements in just the way required by both noise models.

The last sections derive consequences for guessing strategies, examples with and without exact attainment, and the matrix approximation criterion. The detailed estimates are given in tracial norm throughout.

\section{Context and scope}\label{sec:prior}

\subsection{Guessing with delayed information}

Ballester, Wehner and Winter \cite{bw} formulated state discrimination with information released after measurement. Gopal and Wehner \cite{gw} studied its reduction to ordinary discrimination. Carmeli, Heinosaari and Toigo \cite{post} relate the resulting guessing probabilities to incompatibility. Their incompatibility witnesses \cite{cht} put such games in a general convex framework. For the source of Section~\ref{sec:intro}, knowledge of the question before measuring gives success one, since the states for a fixed question have orthogonal supports. The problem with the question delayed has the payoff~\eqref{eq:score}.

One can also form the positive operators $S_s/n^{k-1}$. Their traces sum to one, so they define a usual discrimination ensemble. The success probability for that ensemble, multiplied by $n^{k-1}$, is~\eqref{eq:score}. This accounts for the form of the common majorant below. In matrices the dual optimality conditions are the familiar ones from quantum detection theory \cite{ykl}. We derive them directly to control its norm in a general finite tracial algebra.

The distinction between a maximum over strings and a maximum over measurements already arises in comparing different witnesses of incompatibility. For example, the selected operator norm appears in estimates for mutually unbiased bases \cite{dsfb}. Our aim is a universal lower estimate on a prescribed tracial payoff, including the equality information carried by every outcome. The prior on outcomes within a setting, given by trace, is essential. A distribution assigning zero probability to a positive-rank outcome could fail to test relations at that outcome.

\subsection{Which unbiasedness relations?}

For orthonormal bases, mutual unbiasedness is the constant squared overlap condition. Applications and constructions are described in \cite{wf,durt,mw}. The term \emph{mutually unbiased measurements} has several uses. In particular, effects with prescribed Hilbert--Schmidt inner products occur in \cite{kg}. Here already the two-setting condition is an equality of compressed operators. Bell and prepare-and-measure approaches to mutual unbiasedness include \cite{tav,fk}, and the relation to operator-valued Hadamard matrices is developed in \cite{fkn}.

Farkas \cite{farkas} proposed higher-order unbiasedness for bases. Designolle and Farkas \cite{df} treat arbitrary-rank projective measurements, give constructions and obstructions, and analyze compatibility for three-fold unbiased measurements. Their algebraic equations and the spectral characterization are also studied by the Omega Institute \cite{omega}. We use the explicit symmetrized cycle equations~\eqref{eq:cycle} and prove the implications needed here within that formulation. In particular our proof does not require a general converse from a list of spectral data to the operator equations.

The differential operators in~\eqref{eq:poly} belong to the mixed characteristic polynomial framework of Marcus, Spielman and Srivastava \cite{mss}. The selected-sum theorem of \cite{selected} gives, for all $k$,
\[
 \max_s\|S_s(w)\|\ge\lambda(w)
\]
and relates near equality to these cycles. That theorem alone gives no lower bound on $L_P(w)$, since the inequality between the two optimization problems points in the other direction. For instance a single one-dimensional common eigenspace can force the selected norm to be one while accounting for a vanishing fraction of the score.

\subsection{Compatibility and perturbations}

We follow the operational distinction between different noise models in \cite{hkr,dfk}. Surveys of compatibility and its applications include \cite{hmz,guhne}. Alternative geometric descriptions appear in work on the matrix diamond and jewel \cite{diamond,jewel}. Results for qubit observables \cite{bh}, finite phase spaces \cite{chtfour,cct}, adaptive constructions \cite{adaptive} and symmetry methods \cite{nguyen} give other ways of producing or constraining parents. Our setting allows arbitrary projective ranks, no symmetry of the tuple, and different noise parameters at different settings.

The relation between joint measurement and steering \cite{quintino,uola,ubgp} gives additional reasons to keep track of exact marginals. General results on quantitative resource comparisons and discrimination witnesses include \cite{cs,ob}. Here we compare two compatibility regions with the support inequalities of one polynomial. We need no converse converting a small average error into an exact operator inequality on the unchanged tuple.

For perspective on universal compatibility minima, see Designolle \cite{sos}, Designolle and Farkas \cite{df}, the four-outcome result \cite{fourout} and the Omega Institute's analysis of equality for triples \cite{omegatriple}. The last work investigates reducing subspaces at equality and a limiting tracial representation using physical visibility. Our score uses a specified faithful trace and tests the relations on the whole algebra at equality. No universal physical visibility certificate is invoked in our proofs. In particular the positive gap for three outcomes obtained below is a gap for the score. It does not determine the least physical visibility of ternary triples.

\subsection{Dependence on the earlier selected-sum result}

We specify the overlap with \cite{selected} to distinguish the two stability arguments. The elementary root identities and the word expansion in Sections~\ref{sec:poly} and~\ref{sec:words} adapt Sections 3 and 6 of that paper. The contour estimate, the top residue and its marginals below adapt Sections 8--11 there. We give proofs with the cycle error as input throughout. The three-outcome obstruction and the Hadamard models are included with their earlier sources. The lower score estimate proceeds instead from a bounded common majorant and a two-row remainder formula. The simultaneous perturbation keeps the signed marginals until a common order bound has been chosen for the entire weight simplex. It produces exact marginal constraints for a changed tuple, going beyond the approximate marginals of \cite{selected}.

\section{A bounded optimal majorant}\label{sec:dual}

We shall use the tracial inequalities
\begin{equation}\label{eq:ideal}
 |\tau(X^*Y)|\le\|X\|_2\|Y\|_2,\qquad
 \|UXV\|_2\le\|U\|\|V\|\|X\|_2.
\end{equation}
The first is Cauchy--Schwarz. For the second bound $U^*U$ by $\|U\|^2I$ inside the trace, cycle $V$ to the left and bound $VV^*$ by $\|V\|^2I$. The same argument gives $\|X\|_2\le\|X\|$ and $\|X^*\|_2=\|X\|_2$. We use $\Re$ for real part.

\begin{proposition}\label{prop:majorant}
For every $k,n$ and $w\in\wt$, there is an optimal parent and
\begin{equation}\label{eq:dual}
 L_P(w)=\min\{\tau(C): C=C^*\in\M,\ C\ge S_s(w)\ \forall s\}.
\end{equation}
The minimizer is unique. For any maximizing parent it satisfies
\begin{equation}\label{eq:dualoptimizer}
 C=\sum_s S_s G_s=\sum_s G_s S_s,\qquad
 0\le C\le I,\qquad (C-S_s)G_s=0\quad\forall s.
\end{equation}
\end{proposition}
\begin{proof}
The interval $[0,I]$ is ultraweakly closed in the unit ball, which is compact by the Banach--Alaoglu theorem. The sum constraint is closed. The objective is continuous on this finite product, since each fixed left multiplication and the trace are normal. Hence the maximum exists. For any feasible majorant $D$,
\[
 \tau(D)-\sum_s\tau(S_sG_s)
 =\sum_s\tau(G_s^{1/2}(D-S_s)G_s^{1/2})\ge0.
\]

Fix an optimal $G$. Initially $C=\sum_s S_sG_s$ may appear nonself-adjoint. For $H=H^*$ conjugate all effects by $\exp(\ii tH)$. This gives feasible parents for both signs of $t$. The derivative at zero is
\[
 \ii\sum_s \tau(S_s HG_s-S_sG_sH)
       =\tau\big(\ii(C^*-C)H\big)=0.
\]
Taking $H=\ii(C^*-C)$ gives $C=C^*$ by faithfulness.

For $H\ge0$ and small positive $t$, set $D_t=(I-tH)^{1/2}$. Replace the effects by $D_tG_sD_t$ and add $tH$ to the effect for a fixed string $r$. Positivity and the sum constraint hold. The norm derivative of $D_t$ at zero is $-H/2$. The right derivative of the objective is therefore
\[
 \tau(S_rH)-\tfrac12\tau((C+C^*)H)=\tau((S_r-C)H)\le0.
\]
The choice $H=(S_r-C)_+$ shows $C\ge S_r$. This holds for every string, and $\tau(C)$ equals the achieved score.

If $D$ is any minimizing majorant then the nonnegative summands in the dual difference all vanish. Thus $(D-S_s)^{1/2}G_s^{1/2}=0$ and $DG_s=S_sG_s$. Summing over $s$ proves $D=C$ and also the last assertion of~\eqref{eq:dualoptimizer}.

Finally the representation
\[
 C=\sum_i w_i \sum_a P_{ia}M_{ia}(G)
\]
exhibits a convex combination of contractions. Indeed, on a Hilbert space representing $\M$, the operator row with entries $P_{ia}$ has norm one, and the column with entries $M_{ia}(G)$ has norm at most one since $\sum_a M_{ia}(G)^2\le I$. The positive contraction $C$ has the required order bound.
\end{proof}

\subsection{A deletion inequality}

In the next lemma the number of settings is arbitrary. Single out a row of positive weight $b$ with outcomes $Z_1,\ldots,Z_n$. Fix a selection in every other row and let $S$ be its weighted sum. Define the slack $B=C-S$. Every choice for the remaining row is tested by the same $C$.

\begin{lemma}\label{lem:delete}
For this selection
\begin{gather}
 bpI\le B\le I,\qquad 0\le Z_cB^{-1}Z_c\le b^{-1}Z_c,\label{eq:del}\\
 0\le g-\tau(B^{-1})=\sum_c\tau(g Z_c-Z_cB^{-1}Z_c),
 \qquad g=1/b.\label{eq:delsum}
\end{gather}
Moreover
\begin{equation}\label{eq:dell2}
 \sum_c\|g Z_c-Z_cB^{-1}Z_c\|_2^2
       \le g\big(g-\tau(B^{-1})\big).
\end{equation}
\end{lemma}
\begin{proof}
From $B\ge bZ_c$ for every $c$, average to obtain the lower bound. The upper bound follows from $S\ge0$ and Proposition~\ref{prop:majorant}. Conjugating the first inequality by $B^{-1/2}$ shows $\sqrt b B^{-1/2}Z_c$ is a contraction by taking the product with its adjoint. The reverse product then gives~\eqref{eq:del}. Sum the traces using cyclicity. For each summand the operator $D_c=gZ_c-Z_cB^{-1}Z_c$ is between $0$ and $g I$, so $D_c^2\le gD_c$. This proves~\eqref{eq:dell2}.
\end{proof}

In particular we can work at a spectral parameter where $(tI-S)^{-1}$ may not even exist. It is $B^{-1}$ that is applied to the omitted projections. A scalar model for this inverse will be replaced by a polynomial in $S$.

\subsection{Deficits of a nonoptimal parent}

For any other parent $F$, the dual formula gives
\begin{equation}\label{eq:slackparent}
 L_P(w)- w\cdot\ell(F)
       =\sum_s\|(C-S_s)^{1/2}F_s^{1/2}\|_2^2.
\end{equation}
In particular all optimal parents obey the same complementarity relations. The proof needs no assumption of a strictly positive trace density relative to a specified matrix trace other than faithfulness of the tracial state used throughout. If a central block is assigned trace zero by a nonfaithful state, that block cannot be tested by the score. This is why one would have to pass to the support algebra before making an assertion of exact operator rigidity in that case.

\section{Polynomials and the omitted weight}\label{sec:poly}

We allow nonnegative weights off the simplex when taking derivatives. For a subset $A$ and $i\notin A$, write $A+i=A\cup\{i\}$. A minus sign on a set denotes deletion. Define
\[
 g_A(z)=\frac{\mu_A'(z)}{n\mu_A(z)},\qquad
 \mu_{A+i}=\mu_A(1-w_i g_A).
\]
The following discussion is included to justify every uniform scalar bound used later, especially at vanishing weights.

\begin{lemma}[Insertion and slopes]\label{lem:root}
Each $\mu_A$ is monic of degree $n$ with nonnegative real roots of sum $\sum_{i\in A}w_i$. Adding a positive weight gives a simple new largest root strictly above the previous largest root. On $\wt$ the top root $\lambda$ of the full polynomial is locally smooth in the ambient weights, and
\begin{equation}\label{eq:slope}
 \alpha_i(w)=\partial_{w_i}\lambda(w)
       =\frac{\mu_{[k]-i}'(\lambda)}{n\mu_{[k]}'(\lambda)}
        \in[p,1],\qquad
 w\cdot\alpha(w)=\lambda(w).
\end{equation}
The continuous functions $\lambda-p$ and $\mu_{[k]}'(\lambda)$ have strictly positive minima on the simplex.
\end{lemma}
\begin{proof}
Start with $z^n$. If the roots of $\mu_A$ are $\rho_j$ with repetitions, then
\[
 g_A(z)=\frac1n\sum_{j=1}^n\frac1{z-\rho_j}.
\]
On each bounded interval between different roots this strictly decreases from positive infinity to negative infinity. Beyond the largest root it strictly decreases to zero. Inserting $w_i>0$ creates a simple root in each of these intervals and reduces each old multiplicity by one. This accounts for all $n$ roots, which stay nonnegative. The change in the coefficient of $z^{n-1}$ is $-w_i$.

There is at least one positive weight in the full list. We can add it last, so the full largest root is simple. Local smoothness follows by implicit differentiation at that root, which remains the top one on nearby nonnegative weights by continuity of polynomial roots. The derivative formula follows by differentiating the insertion relation in polynomial form. For $w_i=0$ it gives $\alpha_i=p$. Otherwise put $T=[k]-i$ and take $y_j=(\lambda-\rho_j)^{-1}$ from the roots of $\mu_T$. At the top root $w_i g_T(\lambda)=1$. Substitution gives
\[
 \alpha_i=\frac{(\sum_j y_j)^2}{n\sum_j y_j^2}.
\]
The lower bound follows from positivity and the upper bound from Cauchy--Schwarz. Homogeneity in the full weight vector has degree one for $\lambda$, yielding the stated Euler identity. Since the roots have mean $p$ and the largest one is simple with $n\ge2$, it is strictly larger than $p$. The derivative of a monic polynomial at its simple largest real root is positive here by factorization. Compactness gives both uniform bounds.
\end{proof}

For reference the full polynomial is
\begin{equation}\label{eq:expansion}
 \mu_A(z)=\sum_{\substack{J\subseteq A\\ |J|\le n}}
 (-p)^{|J|}(n)_{|J|}\,w_J z^{n-|J|},
 \qquad w_J=\prod_{i\in J}w_i,
\end{equation}
where $(n)_j=n(n-1)\cdots(n-j+1)$, $(n)_0=1$, and $(n)_j=0$ for $j>n$. This follows directly from choosing the derivative factors. Both the simple root and its separation from the remaining roots are uniform on the simplex. Indeed, a sequence with vanishing separation would have a convergent subsequence of weights and ordered root lists giving a multiple top root.

\subsection{Three settings}

Take $k=3$, and write $t=\lambda(w)$. The positive root is the largest root of
\begin{equation}\label{eq:threecubic}
 z^3-e_1z^2+(1-p)e_2z-(1-p)(1-2p)e_3,
\end{equation}
where $e_j$ are elementary symmetric functions of the weights. This follows by~\eqref{eq:expansion}, with an extra root at zero in the cubic when $n=2$. For equal weights substituting $z=(1+c)/3$ gives the equation stated in Section~\ref{sec:intro}.

For the lower estimate first suppose all three weights are positive. Choose a largest weight $b$ to omit. Denote the others by $u,v$. For the pair $T$ of retained settings
\begin{gather}
 \mu_T(z)=z^{n-2}\big((z-u)(z-v)-uvp\big),\qquad
 g_T(t)=b^{-1}=g,\label{eq:pairpoly}\\
 D=(t-u)(t-v)-uvp,\qquad d=\frac1{tD}.
\end{gather}
In particular $D>0$ by insertion. The root equation, in a useful asymmetric form, is
\begin{equation}\label{eq:rootbalance}
 (t-b)D=pb\big(u(t-v)+v(t-u)\big)+2p^2uvb .
\end{equation}
For example, multiplying $b\mu_T'(t)=n\mu_T(t)$ by $p t^{3-n}$ gives
\[
 tD=(1-2p)bD+pb t(2t-u-v).
\]
Subtracting $bD$ gives~\eqref{eq:rootbalance}.

\begin{lemma}[Uniform pair bounds]\label{lem:pairbounds}
For $b\ge u,v>0$ as above,
\begin{gather}
 t-u,\ t-v\ \ge b\sqrt p,\qquad
 D\ge2puv,\qquad D\ge \tfrac23 p b^2,\label{eq:Dlow}\\
 1\le d\le \frac{81}{2p},\qquad
 \frac{duvp}{g}\le\frac12.
 \label{eq:d}
\end{gather}
\end{lemma}
\begin{proof}
For the pair of weights $b,u$ the larger root exceeds $u$ by
\[
 \tfrac12\left(b-u+\sqrt{(b-u)^2+4pbu}\right).
\]
This is at least $b\sqrt p$. To see it, put $a=u/b$ and square when $2\sqrt p-1+a>0$. The difference of the squares is $4(1-a)(\sqrt p-p)\ge0$. Inserting the third weight only raises the root. The same argument applies to $v$.

In~\eqref{eq:rootbalance} we have $t-u,t-v\ge t-b>0$ and $b(u+v)\ge2uv$. Thus $D\ge2puv$. Consequently $D+puv\le3D/2$, whereas $D+puv\ge b^2p$ by the first two inequalities. Since $1/3\le b<t\le1$ and $D\le1$, the claimed bounds on $d$ follow. Finally $duvp/g=buvp/(tD)\le1/2$.
\end{proof}

The last inequality is what allows the nonscalar term to be absorbed. The bound on $d$ will keep the rest of the argument uniform as one or both of $u,v$ tend to zero.

\section{Two projections inside the majorant}\label{sec:pair}

Consider an optimal parent and its majorant $C$. Choose independently and uniformly an outcome $X$ of weight $u$ and an outcome $Y$ of weight $v$. These are random operators with expectations $pI$. The randomness here is an averaging device, separate from the source probabilities in the guessing problem. We abbreviate
\[
 S=uX+vY,\qquad B=C-S.
\]
We will continue to write $Z$ for any individual projection of the omitted row, of weight $b$. By Lemma~\ref{lem:delete} we have $\tau B^{-1}\le g$ for every pair.

\subsection{A polynomial with mean scalar}

Define
\begin{align}
 H&=t^{-1}I+d\big((t-u-v)S+S^2\big)\label{eq:H}\\
  &=t^{-1}I+d\big(u(t-v)X+v(t-u)Y+uv(XY+YX)\big).\nonumber
\end{align}
The variable $H$ depends on $X,Y$ but is independent of $Z$. It is self-adjoint. Let
\[
 U=XYX-pX,\quad V=YXY-pY,\qquad E=u^2vU+uv^2V .
\]
These operators satisfy
\begin{equation}\label{eq:HE}
 (tI-S)H=I-dE,\qquad \E E=0,\qquad \E H=gI.
\end{equation}

For the first identity, expanding the cube gives
\[
 S^3-(u+v)S^2+uv S=u^2vXYX+uv^2YXY .
\]
Indeed the three words involving $X$ twice reduce to $XY,YX,XYX$ and the other three mixed words give the reversed list. Thus
\[
 S^3-(u+v)S^2+uv(1-p)S=E .
\]
Since $D=t^2-(u+v)t+uv(1-p)$, multiplication in~\eqref{eq:H} gives the first equation of~\eqref{eq:HE}. The mean of $U$ is zero even with $X$ fixed, and likewise for $V$ with $Y$ fixed. Finally
\[
 \E H=\left(\frac1t+dp\big((u+v)t-2uv(1-p)\big)\right)I .
\]
The scalar equals $g_T(t)$ by logarithmically differentiating the pair polynomial in~\eqref{eq:pairpoly}.

If the two rows are unbiased, $H$ is the exact inverse of $tI-S$. For general rows~\eqref{eq:HE} makes sense even when $tI-S$ is singular or indefinite. In particular none of the next steps uses positivity of this latter operator.

\subsection{The alternating fourth moment}

Introduce
\[
 Q=\E(XYXY)-p^3 I,\qquad q=\tau(Q).
\]
The trace $q$ is real and nonnegative. We do not use any order assertion about $Q$. In general one cannot replace an alternating word by a self-adjoint compression without recording the outside factors.

\begin{lemma}\label{lem:Q}
For these two rows,
\begin{align}
 q&=\E\|U\|_2^2=\E\|V\|_2^2,\label{eq:q}\\
 |\tau(AQ)|&\le p\sqrt q\,\|A\|_2,\qquad A\in\M.\label{eq:Q}
\end{align}
\end{lemma}
\begin{proof}
In the trace of the square of $U$, cyclicity removes one $X$ from the first term, giving
\[
 \tau(U^2)=\tau(XYXY)-2p\tau(XY)+p^2\tau(X).
\]
We have $\E(XY)=p^2I$. Taking expectations yields the identity. Interchanging $X,Y$ has no effect on the alternating trace. Next, $\E(UY)=Q$ and $XU=UX=U$, hence
\[
 \tau(AQ)=\E\tau(UYAX).
\]
Cauchy--Schwarz for the trace and the finite average applies, and
\[
 \E\|YAX\|_2^2
 =\E\tau(XA^*YA)=p^2\|A\|_2^2.
\]
This proves~\eqref{eq:Q}. Independence of $X,Y$ was used in the last step, and $A$ must be fixed in this average.
\end{proof}

\subsection{Two moment identities}

There is a real number $h$ depending only on $n$ and the weights such that
\begin{align}
 \E H^2&=hI+d^2u^2v^2(Q+Q^*),\label{eq:h}\\
 \E\tau(HE)&=d u^2v^2(2t+u+v)q.\label{eq:he}
\end{align}
To check~\eqref{eq:h}, reduce consecutive copies of a letter by idempotence. Every word up to length four that does not reduce to the two alternating words of length four has scalar mean. Indeed a reduced word of length two or three has a singleton letter, which can be averaged first, leaving only one other letter. The exceptional terms are exactly $XYXY$ and $YXYX$ from $(XY+YX)^2$, each with coefficient $d^2u^2v^2$. Their means are $p^3I+Q$ and $p^3I+Q^*$.

For~\eqref{eq:he}, start with the table
\[
 \begin{array}{c|ccc}
      &X&Y&XY+YX\\ \hline
 \E\tau(U\,\cdot)&0&q&2q\\
 \E\tau(V\,\cdot)&q&0&2q .
 \end{array}
\]
The first line uses $UX=XU=U$ and $\E(UY)=Q$. The second follows by interchange and cyclicity. Consequently
\[
 \E\tau(HU)=d v(t+u)q,\qquad
 \E\tau(HV)=d u(t+v)q
\]
by the second form of~\eqref{eq:H}. These are exactly~\eqref{eq:he} after multiplication and addition.

\begin{lemma}\label{lem:h}
Writing $D_n=81/(2p)$ and $H_n=3+2D_n$, we have
\[
 \|H\|\le H_n,\qquad g^2\le h\le H_n^2.
\]
\end{lemma}
\begin{proof}
The bound on $H$ follows from $\|S\|\le u+v\le1$, $|t-u-v|\le1$ and Lemma~\ref{lem:pairbounds}. To estimate the scalar $h$ use the same weights with the coordinate and Fourier bases in dimension $n$. The entries of the Fourier matrix have modulus $1/\sqrt n$, and orthogonality follows by summing roots of unity. Thus every pair of the corresponding rank-one projections obeys $XYX=pX$, so $Q=\E(UY)=0$. Equation~\eqref{eq:h} and positivity of $\E(H-gI)^2$ give the two bounds. The scalar is universal since the nonexceptional mean-word reductions used only the number of outcomes and the weights.
\end{proof}

\section{A positive remainder for the score}\label{sec:remainder}

Use $A=C-tI$ in the next calculation and set $\delta=\tau A$. In particular $\delta=L_P(w)-t$. The goal is to prove $\delta\ge0$ without assuming any sign for $A$.

For $B>0$ invertible and $H=H^*$ the exact identity
\begin{equation}\label{eq:square}
 \tau B^{-1}=2\tau H-\tau(BH^2)
       +\tau\big((I-BH)^*B^{-1}(I-BH)\big)
\end{equation}
is obtained by expanding the last term using cyclicity. Denote its mean remainder by
\[
 R=\E\|B^{-1/2}(I-BH)\|_2^2
   =\E\|B^{1/2}(B^{-1}-H)\|_2^2.
\]
Since $B\le I$ and $\E(I-BH)=\E(dE-AH)=-gA$, we have
\begin{equation}\label{eq:R}
 R\ge \E\|I-BH\|_2^2\ge g^2\|A\|_2^2,\qquad
 R\ge bp\,\E\|B^{-1}-H\|_2^2.
\end{equation}
The first estimate uses convexity of the squared Hilbert space norm. The second uses~\eqref{eq:del}. The bounds have different purposes. The first will pay for the failure of $H^2$ to have scalar mean. The second will permit compression onto every omitted outcome.

\begin{proposition}[Decomposition of the deficit]\label{prop:remainder}
Put $\sigma=g-\E\tau B^{-1}\ge0$. Then
\begin{align}
 h\delta&=\sigma+R+d^2u^2v^2
        \big((2t+u+v)q-2\Re\tau(AQ)\big),\label{eq:raw}\\
 h\delta&\ge\sigma+\tfrac12R+
           d^2u^2v^2(2t+u+v-\tfrac12)q.\label{eq:positive}
\end{align}
In particular
\begin{equation}\label{eq:coarse}
 H_n^2\delta\ge\sigma+\tfrac12R+\tfrac16(uv)^2 q.
\end{equation}
\end{proposition}
\begin{proof}
Since $BH=I-dE+AH$,
\[
 \E\tau(BH^2)=g-d\,\E\tau(EH)+\tau(A\,\E H^2).
\]
Insert the moment formulas~\eqref{eq:h} and~\eqref{eq:he} into~\eqref{eq:square}. The coefficient of $\tau(A)$ is $-h$ on the right of the inverse formula, and $\tau(AQ^*)$ is the conjugate of $\tau(AQ)$. Rearranging gives~\eqref{eq:raw}.

Use~\eqref{eq:Q} and~\eqref{eq:R} to bound the only term of undetermined sign in the following order:
\begin{align*}
 2d^2u^2v^2|\tau(AQ)|
 &\le 2d^2u^2v^2p\sqrt q\,\|A\|_2\\
 &\le 2duv\sqrt q\,\frac{duvp}{g}\sqrt R\\
 &\le \frac R2+2d^2u^2v^2\left(\frac{duvp}{g}\right)^2 q.
\end{align*}
Apply~\eqref{eq:d}. This proves~\eqref{eq:positive}. Since $2t+u+v-1/2\ge 2/3-1/2=1/6$, all remaining terms have nonnegative coefficients and $h>0$ gives $\delta\ge0$. We can now use $h\le H_n^2$ and $d\ge1$ to deduce~\eqref{eq:coarse}.
\end{proof}

\subsection{Why the estimate tests a nonscalar optimizer}

If one began with a scalar $C=t'I$, all appearances of the alternating fourth moment inside $\tau(AQ)$ would involve just $q$. For a general majorant, $C$ can depend on all the projections in the family. It is fixed while the two outcomes are averaged. Thus the $X$ and $Y$ support information in~\eqref{eq:Q} gives the factor $p$, even if $C$ has no symmetry. Dropping this factor makes the estimate from~\eqref{eq:d} unavailable. Likewise, the auxiliary inverse in~\eqref{eq:square} involves $C-S$, which is uniformly positive by averaging the omitted row. There is no inversion of a polynomial model at a possible eigenvalue of a selected sum.

An immediate consequence is the estimate
\begin{equation}\label{eq:dualclose}
 \|C-\lambda(w)I\|_2\le \frac{\sqrt2 H_n}{g}\sqrt\delta.
\end{equation}
In particular the majorant is exactly scalar at equality. This statement, which concerns all of the effects through the same dual variable, will also give a bound on the concentration of good parents.

\subsection{Boundary weights}

Each parent gives a linear function of $w$ with coefficients in $[0,1]$. Taking maxima proves
\begin{equation}\label{eq:lipscore}
 |L_P(w)-L_P(w')|\le\|w-w'\|_1 .
\end{equation}
Together with Lemma~\ref{lem:root}, the nonnegative excess just proved for positive weights implies $L_P(w)\ge\lambda(w)$ also on the boundary. A direction on a proper face ignores the unused settings. To see this, a parent for the used settings can always be extended by filling each unused answer with a deterministic letter. Conversely every parent can be summed over its unused answers. Consequently one should not expect equality on a face to force unbiasedness involving an omitted row.

\section{Recovering every cycle and rank}\label{sec:recovery}

Throughout this section $k=3$ and $b,u,v$ are positive as in Section~\ref{sec:pair}. We use subscripts on constants to record their allowed dependence. For clarity we keep explicit coarse constants in the proof. Let
\[
 J_n=nH_n\big(\sqrt{6/p}+\sqrt3\big),\qquad
 K_n=3J_n/\sqrt p,\qquad T_n=2nK_n .
\]

\begin{lemma}\label{lem:allpairs}
For every selection $X,Y,Z$ the following statements hold.
\begin{align}
 \|XYX-pX\|_2,\ \|YXY-pY\|_2
        &\le n\sqrt6 H_n\frac{\sqrt\delta}{uv},\label{eq:uvpair}\\
 \|ZHZ-gZ\|_2&\le J_n\sqrt\delta,\label{eq:Z}\\
 \|ZXZ-pZ\|_2&\le K_n\frac{\sqrt\delta}{u},\quad
 \|ZYZ-pZ\|_2\le K_n\frac{\sqrt\delta}{v}.\label{eq:zx}
\end{align}
Each reversed pair with $Z$ satisfies the corresponding inequality in~\eqref{eq:zx} with $nK_n$ in place of $K_n$.
\end{lemma}
\begin{proof}
From~\eqref{eq:q} and~\eqref{eq:coarse} each term in either mean square is bounded by $n^2q$. This proves~\eqref{eq:uvpair}. For any individual pair the second estimate of~\eqref{eq:R} gives
\[
 \|B^{-1}-H\|_2\le n\sqrt{R/(bp)}
                \le n H_n\sqrt{6\delta/p}.
\]
Also each summand on the left in~\eqref{eq:dell2} is at most $n^2g\sigma$ after using the mean over pairs, hence at most $3n^2H_n^2\delta$. Compress the first difference with $Z$ and add the two errors. This gives~\eqref{eq:Z}.

With $X$ held fixed, the conditional average over $Y$ is
\[
 \E_Y H=gI+a_X(X-pI),\qquad a_X=du(t-v+2vp).
\]
The coefficient follows from~\eqref{eq:H} and the constant term from the full mean. By Lemma~\ref{lem:pairbounds}, $a_X\ge u\sqrt p/3$. Apply the norm bound~\eqref{eq:Z} to the conditional mean and divide by $a_X$. Averaging over $X$ instead gives the other inequality in~\eqref{eq:zx}. Finally~\eqref{eq:q} applies to any pair of settings and equates the two mean squares. Passing from the reversed mean square to any individual pair costs at most a factor $n$ in norm.
\end{proof}

\subsection{Recovering all cyclic starting points}

The first-order parts of $H$ can now be subtracted from the compression~\eqref{eq:Z}. Explicitly,
\begin{align*}
 ZHZ-gZ
   &=du(t-v)(ZXZ-pZ)+dv(t-u)(ZYZ-pZ)\\
   &\quad+duv\big(Z(XY+YX)Z-2p^2Z\big).
\end{align*}
Here the centering constants follow by averaging $X,Y$ in~\eqref{eq:H}. Equations~\eqref{eq:Z} and~\eqref{eq:zx} give
\begin{equation}\label{eq:xyz}
 \|Z(XY+YX)Z-2p^2Z\|_2
 \le (J_n+2K_n)\frac{\sqrt\delta}{uv}.
\end{equation}
In particular no further loss of a small weight occurs, because the coefficient of each pair error contains exactly the weight needed to cancel its denominator.

Write $R_X=XZX-pX$. Multiplication of the expression on the left of~\eqref{eq:xyz} by $X$ on each side gives
\begin{align*}
 X\big[Z(XY+YX)Z-2p^2Z\big]X
 &=p\big[X(YZ+ZY)X-2p^2X\big]\\
 &\quad +R_X YZX+XZY R_X-2p^2R_X .
\end{align*}
All operators multiplying $R_X$ have norm at most one before the scalar coefficients. This calculation matters for approximate cycles, since cyclicity of the trace alone would not control an operator-valued error at a new starting point. Use~\eqref{eq:ideal} and Lemma~\ref{lem:allpairs} to conclude
\[
 \|X(YZ+ZY)X-2p^2X\|_2\le
 \frac{J_n+2K_n+4nK_n}{p}\frac{\sqrt\delta}{uv}.
\]
The argument with $Y$ uses $YZY-pY$ in the same expansion after exchanging the two retained letters. It gives the identical bound. These estimates prove the lower half of Theorem~\ref{th:main}, for instance with
\begin{equation}\label{eq:explicit}
 c_n=\left(\frac{p}{J_n+2K_n+4nK_n}\right)^2.
\end{equation}
Indeed the reciprocal square root dominates the constants for all pairs and all three-letter relations. The case $uv=0$ was handled by continuity.

\subsection{An imbalance seen in the center}

Here we use a trace cancellation related to the rank argument of \cite[Section 7]{selected}. Let $D$ be a central positive contraction and $X,Y$ any two selected outcomes from different rows. Then
\begin{equation}\label{eq:rank}
 p^2\tau\big(D(X-Y)\big)
 =\tau\big(D(XYX-pX)^2\big)-\tau\big(D(YXY-pY)^2\big).
\end{equation}
Indeed the traces of the fourth-order and second-order terms match by cyclicity, using centrality of $D$. The remaining terms give the formula. Its right side is a difference between two numbers in $[0,e(P)^2]$. Averaging over $Y$ gives a bound in each central part with the same right side.

\begin{corollary}[Trace and rank]\label{cor:rank}
For any $k\ge2$ and any central positive contraction $D$,
\[
 |\tau(D(P_{ia}-pI))|\le n^2 e(P)^2.
\]
For a triple at positive weights this is at most $n^2\delta/(c_n(uv)^2)$. In matrices of dimension $m$ the score of a triple satisfies
\begin{equation}\label{eq:rankgap}
 \delta\ge\frac{c_n(uv)^2}{n^2m}\,
       \max_{i,a}|\operatorname{rank}P_{ia}-m/n|.
\end{equation}
\end{corollary}

In particular a dimension with $n\nmid m$ costs at least $c_n(uv)^2/(n^3m)$ in score. If the center has minimal projections $D_j$ with sum $I$, one may use the sum of those $D_j$ for which the signed discrepancy is positive and then the sum for which it is negative. This yields
\[
 \sum_j|\tau(D_j(P_{ia}-pI))|\le 2n^2 e(P)^2 .
\]
Thus a small score excess controls weighted rank imbalances even when imbalances in different factors cancel in the global trace.

More specific information is available when one of $u,v$ is much smaller than the other. For $X$ in the row of weight $u$ and $Z$ in the largest row,~\eqref{eq:rank} can be averaged using only the two corresponding estimates of Lemma~\ref{lem:allpairs}. Consequently
\[
 |\tau(D(X-pI))|,\ |\tau(D(Z-pI))|
 \le n^4 K_n^2\delta/u^2.
\]
If $v$ is very small, imbalance in these two rows still entails a cost governed by the two weights that participate.

\section{Word expansions on a fixed circle}\label{sec:words}

We return to arbitrary $k,n\ge2$ and $w\in\wt$. The purpose of this section is to approximate the resolvents of all selected sums by rational combinations of words using each letter at most once. These combinations admit a signed marginal formula at the top root. We develop the expansion from \cite[Sections 6 and 8]{selected} directly in terms of $e=e(P)$.

For a fixed string and $A\subseteq[k]$ write
\begin{align}
 S_A&=\sum_{i\in A}w_iP_i,\qquad R_A(z)=(zI-S_A)^{-1},\nonumber\\
 H_A(z)&=\sum_{B\subseteq A}
   \frac{w_B\mu_{A\setminus B}(z)}
        {z^{|B|+1}\mu_A(z)}W_B.
 \label{eq:words}
\end{align}
Thus $H_\varnothing(z)=z^{-1}I$. This notation for the full word expansion is independent of the special polynomial $H$ used in Sections~\ref{sec:pair}--\ref{sec:recovery}. In fact the pair expansion evaluated at $t$ reduces to~\eqref{eq:H}, as is seen by collecting the coefficients of $X,Y,XY+YX$.

\subsection{Recursion and conditional compression}

We use $\E$ now for independent uniform choices of every letter in the displayed index set. A product of distinct selected projections in a fixed order has mean $p^j I$ for length $j$ by successive averaging. Consequently $\E W_B=|B|!p^{|B|}I$.

\begin{lemma}\label{lem:words}
Away from zero and the roots of the polynomials involved,
\begin{align}
 zH_A&= I+\sum_{i\in A}w_i
            \frac{\mu_{A-i}}{\mu_A}P_iH_{A-i},\label{eq:rec}\\
 \E H_A&=g_A I .\label{eq:mean}
\end{align}
On the circle $|z|=3$ and for $i\notin A$ one has
\begin{equation}\label{eq:compress}
 \|P_iH_A P_i-g_A P_i\|_2\le K_{k,n}e
\end{equation}
uniformly in every selection.
\end{lemma}
\begin{proof}
For $B\ne\varnothing$, grouping words by first letter gives $W_B=\sum_{i\in B}P_i W_{B-i}$. The empty term contributes $I$ to $zH_A$. The remaining terms give~\eqref{eq:rec} since removal of the first letter decreases the denominator power of $z$ by one.

Use induction starting with $g_\varnothing=1/z$. Averaging the recursion gives the claimed formula if
\[
 zg_A=1+p\sum_{i\in A}w_i\frac{\mu_{A-i}}{\mu_A}g_{A-i}.
\]
In fact $\mu_A$ is homogeneous of degree $n$ in $z$ and the weights. Multiplying its Euler identity by $1/(n\mu_A)$ and using $\partial_{w_i}\mu_A=-p\mu_{A-i}'$ proves the scalar recursion.

Subtract the mean in~\eqref{eq:words} after compression. The result is the same combination with $W_B$ replaced by $E_{i,B}$. For every $A$, all $n$ roots belong to $[0,1]$, so on the circle
\[
 2^n\le|\mu_A(z)|\le4^n .
\]
The sum of the absolute values of the coefficients is bounded by $2^n(1+1/3)^k/3$. This suffices in~\eqref{eq:compress}.
\end{proof}

\begin{proposition}[Resolvent estimate]\label{prop:resolvent}
For each $A$ and each selection,
\[
 \sup_{|z|=3}\|R_A(z)-H_A(z)\|_2\le C_{k,n}e.
\]
\end{proposition}
\begin{proof}
The assertion is exact for the empty set. On $|z|=3$ both $\|R_T(z)\|$ and $|g_T(z)|$ are at most $1/2$ for every $T$, since the spectrum of $S_T$ and the scalar roots lie in $[0,1]$. Additionally
\[
 \|H_T(z)\|\le k!\,2^n(1+1/3)^k/3
\]
by the same coefficient bound as before.

For $i\in A$, put $T=A-i$ and $P=P_i$. Left multiply $R_A=R_T+w_iR_TP R_A$ by $P$ and solve the resulting equation:
\begin{equation}\label{eq:factor}
 P R_A=(I-w_iP R_T P)^{-1}P R_T .
\end{equation}
The inverse exists in the full algebra by the norm bound. Replacing it by $(I-w_ig_T P)^{-1}$ costs at most
\[
 4 w_i\|P R_TP-g_T P\|_2
 \le4w_i\big(\|R_T-H_T\|_2+K_{k,n}e\big)
\]
in tracial norm. This uses the difference of inverses, the bound two on both inverse norms, and~\eqref{eq:compress}. The rightmost factor in~\eqref{eq:factor} has norm at most $1/2$. Replacing that factor by $PH_T$ costs at most $2\|R_T-H_T\|_2$ after the first replacement. Now
\[
 (I-w_i g_T P)^{-1}P=(1-w_i g_T)^{-1}P
                        =\frac{\mu_T}{\mu_A}P .
\]
Using the induction hypothesis yields
\[
 \left\|P_i R_A-\frac{\mu_{A-i}}{\mu_A}P_iH_{A-i}\right\|_2
       \le C'_{k,n}e .
\]
The equation $zR_A=I+\sum_{i\in A}w_iP_iR_A$ and~\eqref{eq:rec} complete the induction. At most $k$ steps are needed, so the constant is uniform in every weight and all dimensions.
\end{proof}

The fixed circle is useful here. A bound involving inverses near an individual scalar root might depend badly on its distance to the selected spectrum. On this circle every inverse comparison costs only a universal operator norm factor. The polynomial extraction in the next section transfers the estimate back to information on $[0,1]$.

\section{A uniform tail and a positive polynomial}\label{sec:tail}

Keep $K=[k]$ and write $S=S_s(w)$ for a full selected sum. Use the following polynomials and operator, all depending on $w$:
\begin{align}
 D(z)&=z^{k+1}\mu_K(z),&
 F(z)&=\frac{D(z)}{(z-\lambda)D'(\lambda)},&
 J_s&=\res_{z=\lambda}H_K(z).\label{eq:DJ}
\end{align}
Here $D$ denotes a polynomial rather than the scalar used in the pair calculation. Since $D'(\lambda)=\lambda^{k+1}\mu_K'(\lambda)>0$, $F$ is a polynomial of degree $k+n$, with $F(\lambda)=1$. Its coefficients and those of $D$ are bounded uniformly in $w$ by Lemma~\ref{lem:root} and compactness. Moreover $J_s$ is self-adjoint, since the coefficients are real residues and each word sum is closed under reversal. More explicitly,
\begin{equation}\label{eq:resformula}
 J_s=\sum_{B\subseteq K}
 \frac{w_B\mu_{K\setminus B}(\lambda)}
      {\lambda^{|B|+1}\mu_K'(\lambda)}W_B .
\end{equation}
The formula applies also when a pole is removable.

\begin{proposition}[Two polynomial estimates]\label{prop:extract}
For every weight and every string,
\begin{equation}\label{eq:extract}
 \|D(S)\|_2\le C_{k,n}e,\qquad
 \|F(S)^2-J_s\|_2\le C_{k,n}e.
\end{equation}
In particular
\begin{equation}\label{eq:pos}
 \|(S-\lambda I)_+\|_2\le C_{k,n}e.
\end{equation}
\end{proposition}
\begin{proof}
For a scalar polynomial $f$ the identity
\[
 f(S)=\frac1{2\pi\ii}\int_{|z|=3}f(z)R_K(z)\,\dd z
\]
follows by expanding the norm-convergent geometric series of the resolvent on the counterclockwise circle. Replacing $R_K$ by $H_K$ costs at most $3 C_{k,n}e\max_{|z|=3}|f(z)|$ in tracial norm. The product $D H_K$ is polynomial by~\eqref{eq:words}, so its integral vanishes. The product $F^2 H_K$ has no singularity except possibly at $\lambda$, where the residue is $J_s$. Indeed $D$ clears every denominator and $F$ retains every factor of $D$ except one $z-\lambda$. This remains valid when roots below $\lambda$ coincide, including at zero. Both polynomial estimates follow.

For $x\ge\lambda$ in $[0,1]$, every factor of $D(x)/(x-\lambda)$ is nonnegative and at least its value at $\lambda$. Thus
\[
 D(x)\ge D'(\lambda)(x-\lambda).
\]
For every $x\in[0,1]$ we obtain $(x-\lambda)_+^2\le D(x)^2/D'(\lambda)^2$. Applying the spectral calculus and the uniform lower bound on $D'(\lambda)$ proves~\eqref{eq:pos}.
\end{proof}

\begin{corollary}\label{cor:up}
The upper estimate $L_P(w)\le\lambda(w)+C_{k,n}e(P)$ holds uniformly. For $k=3$ this finishes the inequalities in Theorem~\ref{th:main}.
\end{corollary}
\begin{proof}
For any parent $G$ we have
\begin{align*}
 \sum_s\tau(S_sG_s)-\lambda
 &\le \sum_s\|(S_s-\lambda I)_+\|_2\|G_s\|_2\\
 &\le\left(\sum_s\|(S_s-\lambda I)_+\|_2^2\right)^{1/2},
\end{align*}
because $\sum_s\tau(G_s^2)\le1$. Apply~\eqref{eq:pos} and absorb $n^{k/2}$ into the constant.
\end{proof}

\subsection{A bound on the support of a good parent}

The preceding proof controls concentration of any nearly optimal parent. Given $\rho>0$ let
\[
 E_s^-=\id_{(-\infty,\lambda-\rho]}(S_s),\qquad
 E_s^+=\id_{[\lambda+\rho,\infty)}(S_s),
\]
with $\id_J$ denoting spectral projection on the interval $J$. These projections need not commute with the parent effects. For a parent with score at least $\lambda-\eta$, $\eta\ge0$, comparison of the positive and negative parts gives
\begin{equation}\label{eq:leak}
 \sum_s\tau(E_s^-G_s)\le(\eta+C_{k,n}e)/\rho,\qquad
 \sum_s\tau(E_s^+G_s)\le C_{k,n}e^2/\rho^2 .
\end{equation}
The first inequality uses the previous upper bound on the positive contribution and the order bound $(\lambda I-S_s)_+\ge\rho E_s^-$. The second follows from $G_s\le I$ and $\rho^2 E_s^+\le(S_s-\lambda I)_+^2$.

For three settings we can also control both sides directly by the common majorant, paying a squared inverse window width. Let $F$ have score at least $L_P(w)-\eta$ and assume positive weights. In the Hilbert direct sum of the tracial spaces use
\[
 (S_s-\lambda I)F_s^{1/2}
 =(C-\lambda I)F_s^{1/2}-(C-S_s)F_s^{1/2}.
\]
The first vector has squared norm $\|C-\lambda I\|_2^2$ by summing the effects. The second has squared norm at most $\eta$ by~\eqref{eq:slackparent} and $0\le C-S_s\le I$. Hence
\begin{equation}\label{eq:jointwindow}
 \sum_s\tau\big((E_s^-+E_s^+)F_s\big)
 \le \frac{\big(\sqrt2 H_n\sqrt\delta/g+\sqrt\eta\big)^2}{\rho^2}.
\end{equation}
This has no inverse power of a small weight. The bound tests the effects of the given parent. It does not imply that each selected sum has no spectrum outside the window.

\section{Exact marginals before positivity}\label{sec:res}

For clarity, throughout this section the notation $\E[\cdot\mid s_i=a]$ means uniform averaging over the other $k-1$ labels with the letter at $i$ fixed. This indexing remains valid if several projections in a row are zero. Conditioning on an operator value would obscure this multiplicity.

\begin{theorem}[Signed marginals]\label{th:signed}
Let $J_s$ be given by~\eqref{eq:DJ}. With $c_0=n^{1-k}$ and $r_i=(\alpha_i-p)/(1-p)$,
\begin{align}
 \sum_s c_0 J_s&=I,\label{eq:signedsum}\\
 \sum_{s:s_i=a} c_0J_s
   &=\alpha_i P_{ia}+\frac{1-\alpha_i}{n-1}(I-P_{ia})\nonumber\\
   &=r_i P_{ia}+(1-r_i)pI.\label{eq:signedmargin}
\end{align}
No smallness assumption on $e(P)$ is needed.
\end{theorem}

\begin{proof}
We supply the algebra of the residue calculation in \cite[Section 10]{selected}. Since $\E H_K=g_K I$ and $g_K$ has residue $1/n$ at the simple root $\lambda$, the full sum follows at once.

Fix $i$, write $T=K-i$ and $P_i=P_{ia}$. In a word of length $j$ containing the fixed letter, the conditional mean is $p^{j-1}P_i$ in place of $p^jI$. Consequently
\begin{equation}\label{eq:conditional}
 \E[H_K(z)\mid s_i=a]=g_K(z)I+U(z)(nP_i-I),
\end{equation}
where $U(z)$ is the contribution of the words containing $i$ to the full scalar mean,
\[
 U(z)=\frac{w_i}{nz^2\mu_K(z)}
   \sum_{B\subseteq T} (|B|+1)!\,
       \frac{w_B}{(nz)^{|B|}}\mu_{T\setminus B}(z).
\]
We need the polynomial identity
\begin{equation}\label{eq:factorial}
 \sum_{B\subseteq T} (|B|+1)!\,
       \frac{w_B}{(nz)^{|B|}}\mu_{T\setminus B}(z)
       =\frac{z^2\mu_T''(z)}{n(n-1)} .
\end{equation}
The left side is a priori a Laurent polynomial. Both sides are multiaffine in the weights. Consider a monomial in $a$ distinct weights, factoring out $z^{n-a}/n^a$. By~\eqref{eq:expansion} the remaining coefficient on the left is
\begin{align*}
 \sum_{j=0}^a\binom aj(j+1)!(-1)^{a-j}(n)_{a-j}
 &=a!\,[x^a]\,(1-x)^n\sum_{j\ge0}(j+1)x^j\\
 &=(-1)^a(n-2)_a.
\end{align*}
The same answer on the right follows by differentiating twice and using
\[
 (n)_a(n-a)(n-a-1)=n(n-1)(n-2)_a
\]
for $a\le n$. The coefficients vanish for $a>n$, so the identity holds even when $k$ exceeds $n$.

Substitution in~\eqref{eq:conditional} gives
\[
 g_K+(n-1)U=\frac{\mu_K'}{n\mu_K}
            +\frac{w_i\mu_T''}{n^2\mu_K}
           =\frac{\mu_T'}{n\mu_K}.
\]
At $\lambda$ this has residue $\alpha_i$ by~\eqref{eq:slope}. Since the residue of $g_K$ is $p$, the coefficient of $I-P_i$ in the conditional residue is
\[
 p-\frac{\alpha_i-p}{n-1}=\frac{1-\alpha_i}{n-1}.
\]
All coefficient statements are polynomial identities before evaluating the projection, so they cover $P_i=0$ and $P_i=I$. The conditional average uses exactly $n^{k-1}$ strings, proving~\eqref{eq:signedmargin}.
\end{proof}

\subsection{Two consequences for exact tuples}

If $e=0$,~\eqref{eq:extract} shows $D(S_s)=0$ and $J_s=F(S_s)^2$. Faithfulness is used here to turn zero tracial norm into zero operator. At all roots of $D$ below $\lambda$ the polynomial $F$ vanishes, while $F(\lambda)=1$. It follows by spectral calculus that
\[
 J_s=\id_{\{\lambda\}}(S_s).
\]
The zero projection is allowed in this formula. In particular $c_0J_s$ form a parent whose score vector equals $\alpha(w)$ by~\eqref{eq:signedmargin}. Euler's identity and Corollary~\ref{cor:up} show its optimality. For any other optimal parent the majorant $\lambda I$ is feasible by~\eqref{eq:pos} and hence optimal. Equations~\eqref{eq:dualoptimizer} force that parent to have each effect supported on the same spectral projection. This support condition need not determine the effects individually.

Already for a general tuple the signed marginals in~\eqref{eq:signedmargin} are positive. Their individual positivity gives no guarantee of a common positive realization. Replacing each signed effect with the nearby positive $c_0 F(S_s)^2$ would disturb the exact linear equalities. Our next construction pays for the negative parts by adding a common operator at every string, so that the exact dependence on the slopes is preserved.

\section{A common correction for the entire simplex}\label{sec:correct}

Fix $k,n$. First we give a finite-dimensional comparison of coefficient vectors. All norms in the conclusion below refer to evaluated operators, so the coefficient space may be very large without depending on the algebra.

\begin{lemma}[Simultaneous domination]\label{lem:dom}
Let $\mathcal W$ be a finite list of words in self-adjoint letters with evaluation at a tuple of contractions $P$ denoted by $W(P)$. Let $a(w)$ be a continuous real coefficient vector on a compact parameter space $\Omega$, and assume
\[
 E(w,P)=\sum_{W\in\mathcal W}a_W(w)W(P)
\]
is self-adjoint. Write $m$ for the dimension of the span of the coefficient vectors. There exist $w_1,\ldots,w_m\in\Omega$ depending only on the coefficients such that
\begin{equation}\label{eq:dom}
 -N(P)\le E(w,P)\le N(P)\quad\forall w,\qquad
 N(P)=\sum_{j=1}^m |E(w_j,P)|.
\end{equation}
For every tracial state we have $\|N(P)\|_2\le m\sup_w\|E(w,P)\|_2$.
\end{lemma}
\begin{proof}
For $m=0$ there is nothing to do. Choose coordinates on the span and maximize the absolute determinant of an ordered $m$-tuple of coefficient vectors. Compactness gives attainment and the spanning property gives a positive value. Cramer's rule expresses any $a(w)$ in this basis with each coefficient of absolute value at most one, since replacing one column cannot increase the determinant. Evaluation is linear and $-|T|\le T\le |T|$ for self-adjoint $T$. Summation proves the order inequalities without any commutation assumption. The norm bound follows from $\||T|\|_2=\|T\|_2$.
\end{proof}

\subsection{The choice of words}

For each string set
\[
 E_s(w,P)=F(S_s(w))^2-J_s(w).
\]
This use of $E_s$ denotes a polynomial error, distinguished by its single string index from the cycle errors $E_{i,B}$. Write the polynomial in the formal letters $P_1,\dots,P_k$ attached to that string. The unreduced words of length at most $2(k+n)$ suffice, including the constant word, by the degree of $F$ and formula~\eqref{eq:resformula}. The coefficients are real, continuous in $w$, and independent of $P$ and the string. In particular, we may use one list of maximizers in Lemma~\ref{lem:dom} for all strings. The integer $m$ is at most
\[
 1+k+\cdots+k^{2(k+n)}.
\]
Even when evaluation gives additional linear relations, we use the basis chosen before evaluation.

Set
\begin{equation}\label{eq:N}
 N=n^k c_0\sum_{s\in[n]^k}\sum_{j=1}^m |E_s(w_j,P)|,\qquad
 B=(I+N)^{-1/2}.
\end{equation}
The letters $N,B$ in the rest of this construction refer only to these two operators. We have
\begin{equation}\label{eq:Nbound}
 0\le N,\qquad \|N\|\le C_{k,n},\qquad
 \|N\|_2\le C_{k,n}e(P).
\end{equation}
The uniform operator bound follows from bounded coefficients and contractivity of the letters. The tracial bound uses~\eqref{eq:extract}. Most importantly,
\[
 -\frac{N}{n^k}\le c_0 E_s(w,P)\le\frac{N}{n^k}
                  \qquad\text{for every }s,w.
\]
We included contributions from all strings in~\eqref{eq:N} so that this holds with the same added operator for each individual string.

\subsection{Positivity and marginal bookkeeping}

Define the tuple
\begin{equation}\label{eq:A}
 A_{ia}=B(P_{ia}+pN)B .
\end{equation}
These are positive and sum to $I$ in each row. In particular $0\le A_{ia}\le I$. For each $w$ use the family
\begin{equation}\label{eq:G}
 G_s(w)=B\left(c_0J_s(w)+\frac{N}{n^k}\right)B .
\end{equation}
It is positive since the expression in parentheses dominates $c_0 F(S_s(w))^2$. By~\eqref{eq:signedsum} it sums, before congruence, to $I+N$ and hence afterwards to $I$. Its marginals are exactly
\begin{align}
 M_{ia}(G(w))
 &=B\big(r_iP_{ia}+(1-r_i)pI+pN\big)B\nonumber\\
 &=r_i A_{ia}+(1-r_i)pI.\label{eq:actualmarg}
\end{align}
The term $pN$ results from the count $n^{k-1}$ of strings in each marginal. It splits into $r_i pN$ for the new tuple and $(1-r_i)pN$ for the identity $B(I+N)B=I$. No commutation of $P_{ia}$ with $B$ has been used.

Compare the same marginal with $\alpha_i A_{ia}$. The difference is
\[
 (1-r_i)p(I-A_{ia})\ge0,
\]
since $\alpha_i=r_i+(1-r_i)p$. Thus this one parent handles both requested slope vectors. Also
\[
 \|B-I\|_2\le\tfrac12\|N\|_2
\]
by the scalar inequality $0\le1-(1+x)^{-1/2}\le x/2$ for $x\ge0$. Telescoping gives
\begin{equation}\label{eq:d2}
 d_2(A(P),P)\le 2\|B-I\|_2+p\|N\|_2\le C_{k,n}e(P).
\end{equation}
In particular $A(P)=P$ whenever the cycle relations hold.

\subsection{A continuous family of witnesses}

For the fixed choice of weights in~\eqref{eq:N}, the resulting $A$ does not depend on the weight supporting a given marginal. The parents in~\eqref{eq:G} do depend on it, continuously in operator norm by~\eqref{eq:resformula}. In fact there is a uniform operator Lipschitz constant in $w$ on the simplex. The coefficients of the residue have continuous first derivatives on a neighborhood of each simplex point, by simplicity of the top root and nonvanishing of the denominators. These derivatives are bounded on the compact simplex. Integrate along a segment and use $\|B\|\le1$ and boundedness of the words. This controls all the parents at the explicitly parametrized boundary vectors. Mixing and independently erasing outputs, as below, will fill in the remaining regions without requiring a continuous choice of mixtures.

\section{Regularity of the perturbation}\label{sec:lipschitz}

We now prove the asserted Lipschitz property of the map on tuples. A tracial estimate is important, since spectral absolute value need not have a dimension-independent operator Lipschitz bound.

\begin{lemma}\label{lem:spectral}
If $D,E$ are bounded self-adjoint operators in $\M$ with spectra in a compact interval $J$, and $f:J\to\R$ is Lipschitz, then
\[
 \|f(D)-f(E)\|_2\le {\rm Lip}(f)\,\|D-E\|_2.
\]
\end{lemma}
\begin{proof}
For finite spectra write $D=\sum_i d_i Q_i$, $E=\sum_j e_j R_j$ using their own spectral projections. Then
\[
 \|f(D)-f(E)\|_2^2=\sum_{i,j}
            (f(d_i)-f(e_j))^2\tau(Q_i R_j).
\]
This follows by expanding and using the two resolutions of the identity. Each coefficient $\tau(Q_iR_j)=\tau(R_jQ_iR_j)$ is nonnegative. The same formula with the identity function on $J$ gives the desired comparison. Approximation by finite steps of the spectral resolutions gives norm convergence for the operators and for their $f$-images, completing the proof.
\end{proof}

\begin{proposition}\label{prop:lipschitz}
For two projective tuples $P,P'$ in the same algebra,
\[
 d_2(A(P),A(P'))+
 \max_s\sup_{w\in\wt}\|G_s(w,P)-G_s(w,P')\|_2
 \le C_{k,n}d_2(P,P').
\]
For every unital $*$-homomorphism $\pi$ between the algebras, both constructions evaluated on $\pi(P)$ are the images under $\pi$ of their values at $P$.
\end{proposition}
\begin{proof}
For a word of length $j$ in contractions the difference under replacement of the tuple has $2$-norm at most $j d_2(P,P')$. This follows by telescoping and~\eqref{eq:ideal}. Use the unreduced coefficients in Lemma~\ref{lem:dom}, the uniform coefficient bounds and Lemma~\ref{lem:spectral} for $f(x)=|x|$ to get
\[
 \|N(P)-N(P')\|_2\le C_{k,n}d_2(P,P').
\]
A second application with $f(x)=(1+x)^{-1/2}$ on the nonnegative interval containing both spectra gives the bound for $B$ with an extra factor $1/2$. Equations~\eqref{eq:A} and~\eqref{eq:G} now give the proposition by telescoping, using the uniform operator bounds for the other factors. The formulas involve only algebra operations, fixed scalar choices and continuous functional calculus, all of which are preserved by $\pi$.
\end{proof}

Thus the change of the measurements can be made consistently across matrix sizes. For example if $P$ is enlarged to $P\otimes I_d$ then the constructed tuple enlarges to $A(P)\otimes I_d$ with no change of the coefficients or weights. A similar consistency holds for direct sums with an arbitrary distribution of the trace over the summands.

\section{From weights to the two regions}\label{sec:outer}

We complete the proof of Theorem~\ref{th:repair} and give an interpretation in terms of the overlap body. The support argument is closely related to the one for exact tuples in \cite[Section 11]{selected}. We give the two noise calculations separately since uniform white noise cannot be read off from a lower operator bound alone.

\subsection{Convexity, order and separation}

Call a subset of the cube downward closed if $0\le y\le x$ coordinatewise and membership of $x$ imply membership of $y$. For a compact set $E\subseteq[0,1]^k$ put
\[
 \downarrow\!\conv E=
 \{x\in[0,1]^k:x\le y\text{ for some }y\in\conv E\}.
\]
The convex hull is compact by the finite-dimensional Carath\'eodory theorem. The downward hull is the projection of a compact set, so it is compact as well.

The three bodies $\sbody(P),\vbody(A),\dbody(A)$ are compact and convex. For compactness, use the parent compactness argument of Proposition~\ref{prop:majorant} together with closedness of the score, order or equality constraints in the product of the cube and the parent space. Mixing parents gives convexity. Downward closure for the first two is immediate. For the third, given a parent with vector $r$ and a vector $0\le r'\le r$, keep answer $i$ with probability $r_i'/r_i$ if $r_i>0$ and otherwise replace by a uniform answer, independently at each coordinate. When $r_i=0$ use the uniform answer. More precisely the old answer is used with that probability and the uniform answer with the remaining probability. This stochastic postprocessing of a parent is another parent. Directly its $i$th marginal is
\[
 \theta_i M_{ia}+(1-\theta_i)pI
       = r_i' A_{ia}+(1-r_i')pI,\qquad
 \theta_i=\begin{cases}r_i'/r_i&r_i>0,\\0&r_i=0.\end{cases}
\]

For a nonempty compact downward closed convex subset $B$ of the cube, define $h_B(w)=\max_{x\in B}w\cdot x$. For arbitrary real $w$ we have $h_B(w)=h_B(w_+)$, since all negatively weighted coordinates can be set to zero. By separation, membership of a nonnegative $x$ is equivalent to $w\cdot x\le h_B(w)$ for all $w\in\wt$. By the definition of the overlap body,
\[
 h_{\sbody(P)}(w)=L_P(w),\qquad w\in\wt.
\]

\begin{lemma}\label{lem:hulls}
Let $r(w)=(\alpha(w)-p\id)/(1-p)$. Then
\begin{align*}
 \vbody_* &\subseteq\downarrow\!\conv\{\alpha(w):w\in\wt\},\\
 \dbody_* &\subseteq\downarrow\!\conv\{r(w):w\in\wt\}.
\end{align*}
\end{lemma}
\begin{proof}
On a nonnegative unit-sum normal $w$, the support of the first hull is at least $w\cdot\alpha(w)=\lambda(w)$. This is an upper bound on $w\cdot x$ for $x\in\vbody_*$. For the second hull use
\[
 w\cdot r(w)=\frac{\lambda(w)-p}{1-p}.
\]
Both slope sets are compact by Lemma~\ref{lem:root}. Apply the separation criterion.
\end{proof}

In particular this argument requires no separate convexity theorem for the largest root as a function of the weights. For the inclusions it suffices that the hulls have support at least the prescribed scalar bounds. By~\eqref{eq:actualmarg} the hulls are contained in $\vbody(A(P))$ and $\dbody(A(P))$ respectively. This proves the inner inclusions of~\eqref{eq:repair}.

\subsection{Testing against the original projections}

For any tuple $A$ with $d_2(A,P)=a_0$, we have for each row
\begin{equation}\label{eq:test}
 1-\sqrt n\,a_0\le\sum_a\tau(P_{ia}A_{ia})\le1.
\end{equation}
For the lower bound, subtract the identical row of projections and apply Cauchy--Schwarz over the $n$ coordinates, using $\sum_a\|P_{ia}\|_2^2=1$. For the upper bound use $A_{ia}\le I$.

Suppose $x\in\vbody(A)$. A witnessing parent has $\ell_i(G)\ge x_i-\sqrt n\,a_0$ by~\eqref{eq:test}. If $r\in\dbody(A)$, its witnessing parent has $\ell_i(G)\ge p+(1-p)r_i-\sqrt n\,a_0$. It follows from Corollary~\ref{cor:up} that, for all $w\in\wt$,
\begin{equation}\label{eq:testbounds}
 w\cdot x\le\lambda(w)+\xi,\qquad
 w\cdot\chi(r)\le\lambda(w)+\xi,\qquad
 \xi=C_{k,n}e(P)+\sqrt n\,a_0 .
\end{equation}
For $A=A(P)$ the error is $O_{k,n}(e(P))$.

Now put $\beta_0=\min_{w\in\wt}\lambda(w)$ and $\beta_1=\beta_0-p$, both strictly positive by Lemma~\ref{lem:root}. The rescaled vectors
\[
 x'=\frac{\beta_0}{\beta_0+\xi}x,\qquad
 r'=\frac{\beta_1}{\beta_1+\xi}r
\]
belong to $\vbody_*,\dbody_*$ respectively. For instance
\[
 (1-p)w\cdot r'\le\frac{\beta_1}{\beta_1+\xi}
                   (\lambda(w)-p+\xi)\le\lambda(w)-p .
\]
The sup norm changes are at most $\xi/\beta_0,\xi/\beta_1$. Together with the inner inclusions this proves~\eqref{eq:haus}.

Finally choose the particular parent $G(w)$ in~\eqref{eq:G}. Its marginals are given by~\eqref{eq:actualmarg}. Applying~\eqref{eq:test} before taking the weighted score yields
\begin{equation}\label{eq:attain}
 L_P(w)\ge w\cdot\ell(G(w))\ge w\cdot\alpha(w)-\sqrt n\,a_0
                   =\lambda(w)-\sqrt n\,a_0 .
\end{equation}
This and Corollary~\ref{cor:up} prove~\eqref{eq:upper}. All assertions of Theorem~\ref{th:repair} have now been proved.

\begin{corollary}\label{cor:equal}
If $e(P)=0$ then
\[
 \sbody(P)=\vbody(P)=\vbody_*,
 \qquad \dbody(P)=\dbody_*,
 \qquad h_{\vbody_*}(w)=\lambda(w)\quad(w\in\wt).
\]
\end{corollary}
\begin{proof}
The map fixes $P$. The statements about $\vbody,\dbody$ follow from zero Hausdorff error. Equation~\eqref{eq:upper} and separation give the other two identities.
\end{proof}

For $k=3$, faithfulness of $\tau$ converts $e(P)=0$ into the exact cycle identities. By~\eqref{eq:main} they follow from equality at just one positive weight. Conversely Corollary~\ref{cor:equal} gives equality in every direction, proving the equivalence in Theorem~\ref{th:main}.

\section{Guaranteeing the same success in every row}\label{sec:common}

For a projective triple define the best uniform lower guarantee
\[
 m(P)=\max_G\min_{1\le i\le3}\ell_i(G).
\]
Unlike the mean for uniform setting weights, this criterion allows a setting chosen adversely after the parent strategy is fixed. The same model value governs the two problems at unbiasedness. In fact one can again recover all the relations from the scalar $m(P)$.

\subsection{The smallest top root}

Let $\bar w=(1/3,1/3,1/3)$ and $t_0=\lambda(\bar w)$. We give a direct quantitative comparison independent of the existence of unbiased tuples.

\begin{lemma}\label{lem:strict}
For some $a_n>0$,
\[
 \lambda(w)\ge t_0+a_n\|w-\bar w\|_{\ell^2}^2
                           \qquad(w\in\Delta_3).
\]
\end{lemma}
\begin{proof}
Set $h_i=w_i-1/3$, $V=\sum_i h_i^2$ and $\ell=t_0-1/3>0$, using strict insertion. Write $q_w$ for the cubic~\eqref{eq:threecubic}. Elementary expansion gives
\[
 e_2(\bar w)-e_2(w)=V/2,\qquad
 e_3(\bar w)-e_3(w)=V/6-h_1h_2h_3 .
\]
First suppose $\max_i w_i\le t_0$. Then $-h_1h_2h_3\le \ell V/3$. Indeed it is enough to consider one negative deviation and two positive ones $a,b\le\ell$, with third deviation $-a-b$. We have $V=(a+b)^2+a^2+b^2\ge6ab$, hence $(a+b)ab\le \ell V/3$. It follows that
\begin{align*}
 q_{\bar w}(t_0)-q_w(t_0)
 &=(1-p)\left[\frac{t_0 V}2
          -(1-2p)\left(\frac V6-h_1h_2h_3\right)\right]\\
 &\ge(1-p)V\left(\frac{t_0}{2}-\frac16-\frac\ell3\right)
   =(1-p)\ell V/6.
\end{align*}
Here $e_3(\bar w)-e_3(w)\ge0$ by the arithmetic-geometric mean inequality. Since $q_{\bar w}(t_0)=0$, a nonzero deviation forces $q_w(t_0)<0$, so its largest root exceeds $t_0$. The absolute derivative of the cubic on $[0,1]$ is at most six, giving the desired estimate in this case.

On the compact set $\max_i w_i\ge t_0$, the top root is strictly above $t_0$. Indeed, for at least two positive weights the root exceeds the largest weight by insertion. For only one the root is one, whereas $t_0<1$ since the three equal weights give a positive second elementary symmetric coefficient of the root polynomial. Since $V\le2/3$, compactness gives the remaining uniform constant.
\end{proof}

\begin{theorem}[Uniform guessing]\label{th:common}
There are constants $a_n',b_n'>0$ depending only on the outcome number such that every projective triple satisfies
\[
 a_n' e(P)^2\le m(P)-t_0\le b_n' e(P).
\]
A single parent achieves success at least $t_0$ for every setting, and unless all cycles hold it can do strictly better for every setting simultaneously.
\end{theorem}
\begin{proof}
The largest $t$ with $t\id\in\sbody(P)$ is precisely $m(P)$. The support characterization proves
\[
 m(P)=\min_{w\in\Delta_3} L_P(w).
\]
The upper estimate follows at $\bar w$ by Corollary~\ref{cor:up}. When the minimum weight is at least $1/6$, the lower estimate at that direction follows from Theorem~\ref{th:main} with $uv\ge1/36$ and Lemma~\ref{lem:strict}. Otherwise the latter lemma gives a gap from $t_0$ of at least $a_n/36$. Since $e(P)\le4$ by the triangle inequality for the two-letter and three-letter expressions, this too dominates a constant times $e(P)^2$. Taking the minimum proves the theorem, and attainment follows from compactness of the parent space.
\end{proof}

In particular, this guarantee concerns the probabilities of correctly guessing labels drawn from the specified prior within each row. It does not claim a uniform conditional probability for every individual label. The latter requirement could put a constraint on a subspace of arbitrarily small trace.

\subsection{What an approximately optimal strategy can reveal}

There is a quantitative consequence concerning the individual scores of a near maximizer of a fixed weighted problem. Suppose $w$ is positive, with $\rho=\min_i w_i$, and a parent $G$ has $w\cdot\ell(G)\ge L_P(w)-\eta$ where $\eta\ge0$. Then
\begin{equation}\label{eq:direction}
 \max_i|\ell_i(G)-\alpha_i(w)|
       \le C_{n,\rho}\sqrt{\eta+e(P)} .
\end{equation}
To see this, for $i\ne j$ use the tangent direction $d=e_i-e_j$ of the simplex, with $e_i$ now a coordinate vector. For $0<s\le\rho/2$,
\begin{align*}
 \pm s\,d\cdot\ell(G)
 &\le L_P(w\pm sd)-L_P(w)+\eta\\
 &\le\lambda(w\pm sd)-\lambda(w)+C_ne(P)+\eta .
\end{align*}
The second line uses the upper and lower inequalities for a triple. The top root is twice continuously differentiable near every point of the simplex, with uniformly bounded second derivative on tangent segments by compactness. Taylor's inequality and division by $s$ bound $|d\cdot(\ell(G)-\alpha(w))|$ by
\[
 C_n s+(C_ne(P)+\eta)/s .
\]
Take $s=\sqrt{e(P)+\eta}$ when this belongs to $(0,\rho/2]$, use the trivial bound when it is larger, and take a limit when the numerator vanishes. Finally the weighted mean of the coordinate differences lies between $-\eta$ and $C_ne(P)$ by Euler's identity. Subtract that mean to deduce~\eqref{eq:direction}, using the trivial bound also for $\eta+e(P)>1$.

At equality every optimal parent therefore has the same score vector. This is a conclusion about $k$ trace pairings and allows different effects or different marginals with the same pairings. For small excess $\delta$ measured in one positive direction, the bound becomes $O_{n,\rho}(\sqrt\eta+\delta^{1/4})$. The square-root control of the cycles and the support window estimate~\eqref{eq:jointwindow} use different information from this directional argument.

\section{Qubits and the sharp powers}\label{sec:qubit}

For binary projections write $P_{i,\pm}=(I\pm A_i)/2$ with self-adjoint involutions $A_i$. Pair unbiasedness is equivalent to
\[
 A_iA_j+A_jA_i=0,\qquad i\ne j.
\]
Indeed the pair equations state that both diagonal compressions of $A_j$ vanish with respect to the sign splitting of $A_i$. This is precisely anticommutation. For three different indices, pair anticommutation suffices for the cycle condition. To check it with signed involutions $A,B,C$, use
\[
 \frac{I+B}{2}\frac{I+C}{2}+
 \frac{I+C}{2}\frac{I+B}{2}=\frac{I+B+C}{2}
\]
and compress by the positive sign of $A$. This relation between overlaps and anticommutators is also relevant to uncertainty estimates such as \cite{ktw}.

\subsection{The qubit formula}

Use the three Pauli matrices
\[
 \sigma_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 \sigma_2=\begin{pmatrix}0&-\ii\\\ii&0\end{pmatrix},\quad
 \sigma_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
For a real unit vector $d_i\in\R^3$ take $A_i=d_i\cdot\sigma$. The matrices satisfy $\sigma_i^2=I$ and pairwise anticommute, so $(a\cdot\sigma)^2=|a|^2I$ for any $a\in\R^3$. Tracelessness determines both eigenvalues for $a\ne0$.

\begin{proposition}\label{prop:qubit}
For any number of such rows in $M_2(\C)$,
\[
 L_P(w)=\frac12+\frac12
       \max_{s\in\{-1,1\}^k}\left|\sum_i w_i s_i d_i\right|.
\]
\end{proposition}
\begin{proof}
The right side is the maximum eigenvalue of the selected sums, hence an upper bound by scalar majorization. Pick one maximizing sign string $s$ and let $a=\sum_iw_i s_i d_i$. The maximum length is nonzero, as the average squared length is $\sum_i w_i^2>0$. The top projections of the sums for $s$ and $-s$ are the two complementary projections for $a\cdot\sigma$. Set the parent equal to these effects on the two strings and zero elsewhere. Its score attains the upper bound.
\end{proof}

For $n=2$ the polynomial~\eqref{eq:expansion} gives
\[
 \lambda(w)=\tfrac12(1+\|w\|_{\ell^2}).
\]
For $k=3$ take first the orthonormal directions. All signs maximize and every antipodal pair gives an optimal parent. Thus even at the exact benchmark the parent need not be unique. This observation accords with the binary analysis of \cite[Section 14]{selected}.

\subsection{Linear growth}

Let $d_1,d_3$ be the first and third coordinate vectors and put $d_2=(\sin\theta,\cos\theta,0)$ for $0<\theta<\pi/2$. Sign maximization gives
\[
 L_P(w)=\frac12+\frac12
 \sqrt{\|w\|_{\ell^2}^2+2w_1w_2\sin\theta}.
\]
At equal weights this is $\tfrac12+\tfrac16\sqrt{3+2\sin\theta}$. Every cycle expression is a fixed polynomial in the projections, hence differs in norm from its value at $\theta=0$ by $O(\theta)$. Conversely, for $X=(I+\sigma_1)/2$ and $Y=(I+A_2)/2$,
\[
 XYX-\tfrac12 X=\tfrac12\sin\theta\,X .
\]
The $2$-norm is $\sin\theta/(2\sqrt2)$. Thus the defect is comparable to $\theta$ as $\theta$ decreases to zero. The score excess at equal weights is also comparable to $\theta$, either by differentiation or by rationalizing the difference of square roots. This proves the sharpness assertion for the upper exponent in Theorem~\ref{th:main}.

The uniform guessing excess in Theorem~\ref{th:common} also grows linearly in this example. If $w_i\ge1/6$ for all $i$, the displayed score exceeds $\lambda(w)$ by at least a positive absolute constant times $\sin\theta$, since the sum of the two square roots after rationalization is at most two. At all other weights Lemma~\ref{lem:strict} gives a fixed gap. These estimates and the upper bound prove the claim.

\subsection{Direct sums and quadratic growth}\label{sec:blocks}

Consider a block diagonal tuple $P=P^{(1)}\oplus P^{(2)}$ in a larger matrix algebra. Put $a$ equal to the trace fraction of the first block. Then
\begin{equation}\label{eq:blockscore}
 L_P(w)=aL_{P^{(1)}}(w)+(1-a)L_{P^{(2)}}(w).
\end{equation}
In fact compression of a parent to each block gives parents, and the off-diagonal terms make no contribution to the trace. Conversely take the direct sum of maximizing parents. The same statements apply in a direct sum of tracial algebras with the specified mixture of the two traces.

Now fix an angle $\theta_0$ strictly between zero and $\pi/2$. Take one copy of the corresponding perturbed triple and $j$ copies of the orthogonal triple. Then $a=1/(j+1)$. Every cycle error is zero on the orthogonal copies, so if the perturbed tuple has defect $e_0>0$ then the full tuple has defect $\sqrt a\,e_0$. Its equal-weight score excess is exactly $a$ times the positive excess on the perturbed block by~\eqref{eq:blockscore}. No lower power below two can hold uniformly with a positive constant. The same conclusion follows for uniform guessing, since $m(P)\le L_P(\bar w)$ and Theorem~\ref{th:common} gives a quadratic lower estimate.

\subsection{The physical regions under direct sums}

For both physical notions the composition rule is different:
\begin{align*}
 \vbody(P)&=\vbody(P^{(1)})\cap\vbody(P^{(2)}),\\
 \dbody(P)&=\dbody(P^{(1)})\cap\dbody(P^{(2)}).
\end{align*}
This follows by compressing the parent inequalities or equalities and using direct sums for the converse. If the second block is a commuting tuple, its regions are the full cubes. Indeed the products of the commuting projections give an exact joint measurement. One may keep the answers or erase them coordinatewise at any desired rates.

Take the first block to be the orthogonal Pauli triple and the second to be a commuting tuple with the same numbers of outcomes and settings. By Corollary~\ref{cor:equal} the physical regions of the whole tuple are precisely $\vbody_*,\dbody_*$ for every positive trace fraction of the first block. Its equal-weight score is
\[
 a t_0+(1-a),
\]
which tends to one as $a\downarrow0$. Consequently even exact agreement of both physical regions with their model values does not imply small tracial score excess. Conversely, taking $a$ close to one makes the score arbitrarily close to $t_0$, while the largest selected norm remains one due to the commuting block. These examples separate all three comparisons used in the paper.

\section{Attainment and the ternary obstruction}\label{sec:examples}

Theorem~\ref{th:main} transfers algebraic constructions and obstructions to the optimum for tracial overlap. The ingredients in this section concerning exact unbiasedness originate in Designolle and Farkas \cite[Theorems 5 and 7]{df}. The use of a norm ideal of sequences for the ternary obstruction and a four-outcome example also occur in \cite[Sections 16 and 17]{selected}. We give the details to specify exactly where the tracial score conclusion enters.

\subsection{Hadamard constructions}

Suppose there exists a real Hadamard matrix $H$ of order $n$, with entries $\pm1$ and $HH^{\mathsf T}=nI$. Choose unitaries $E_1,\ldots,E_n$ on a common finite-dimensional space $\mathcal H$ satisfying
\begin{equation}\label{eq:cliff}
 E_a^*E_{a'}+E_{a'}^*E_a=0,\qquad
 E_aE_{a'}^*+E_{a'}E_a^*=0\qquad(a\ne a').
\end{equation}
One may take $E_1=I$ and $E_{j+1}=\ii A_j$ for anticommuting self-adjoint involutions $A_j$, $1\le j<n$. For example on $(\C^2)^{\otimes(n-1)}$ put
\[
 A_j=\sigma_3^{\otimes(j-1)}\otimes\sigma_1
                  \otimes I^{\otimes(n-1-j)}.
\]
For $j<\ell$ only the factor at $j$ anticommutes in the two products. This proves the required identities. At $n=4$ the three Pauli matrices themselves suffice, giving dimension eight for the construction below.

On $\mathcal H^{\oplus n}$ let $P_a$ be the coordinate projections and let $Q_b,R_c$ be the range projections of the isometries
\[
 V_b=\frac1{\sqrt n}(H_{ab} I)_a,\qquad
 U_c=\frac1{\sqrt n}(H_{ac} E_a)_a .
\]
Each family of columns gives a unitary block matrix by the Hadamard condition. Its range projections form a row. Every overlap between the first row of isometries (coordinate inclusions) and either of the other two rows is $1/\sqrt n$ times a unitary. For the other pair
\[
 V_b^*U_c=\frac1n\sum_a H_{ab}H_{ac}E_a .
\]
The product with its adjoint, in either order, is $I/n$ because the mixed pairs cancel by~\eqref{eq:cliff}. This proves the pair equations in both orders.

The $a$th diagonal block of $Q_bR_c$ is
\[
 \frac1{n^2}\sum_{a'}H_{ab}H_{a'b}H_{a'c}H_{ac} E_{a'}E_a^*.
\]
Adding the adjoint leaves $2I/n^2$. Thus the cycle equation holds at the coordinate corner. To transfer it, for three chosen isometries $D_i$ set $F_{ij}=\sqrt n D_i^*D_j$, unitary by the pair calculation. The compressed product of the other two projections, in order, is $n^{-3/2}F_{12}F_{23}F_{31}$ at the first corner. The corresponding product at the second corner is conjugate by $F_{12}$. The equation for a product plus its adjoint is scalar, so it transfers to all starting points. This gives an exact unbiased triple.

As a specific instance, the tensor square of the matrix with rows $(1,1),(1,-1)$ gives order four. Then
\[
 t_0=\frac{1+\cos(\pi/9)}3,
\]
since the cubic for $c$ reduces to $4c^3-3c=1/2$ with the indicated largest root. The uniform guarantee and the equal-weight score both equal $t_0$. For this tuple the largest common generalized visibility is also $t_0$, with white-noise value $(4t_0-1)/3$, by Corollary~\ref{cor:equal} and Lemma~\ref{lem:strict}. For arbitrary weights, the same parent construction of Section~\ref{sec:res} supplies all the slope vectors. The assertion about this specific generalized visibility is separate from the lower bound for all four-outcome triples in \cite{fourout}.

\subsection{No ternary representation in a nonzero unital algebra}

We give the argument for exact relations in a complex $C^*$-algebra. The generality is useful because the algebra in the sequence argument below need not be a von Neumann algebra.

\begin{lemma}\label{lem:threeout}
There is no triple of three-outcome projective measurements satisfying all the equations~\eqref{eq:three} in a nonzero unital complex $C^*$-algebra.
\end{lemma}
\begin{proof}
Index the rows as $P_a,Q_b,R_c$ with labels $0,1,2$. For any two projections from distinct rows the corresponding product multiplied by $\sqrt3$ is a partial isometry from the second to the first by the pair identities. In particular every projection is nonzero, since a zero projection would force every projection in a different row to vanish.

Let $e=Q_0$ and use the corner $\mathcal B=e\M e$ with unit $e$, here writing $\M$ for the given $C^*$-algebra. Put
\[
 D_a=\sqrt3\,P_a Q_0,\qquad
 V_b=\sqrt3\,Q_b P_0 D_0,\qquad
 U_0=\sqrt3\,R_0 P_0 D_0 .
\]
They have common initial projection $e$ and respective final projections $P_a,Q_b,R_0$. In particular $V_0=e$ since $3Q_0 P_0 Q_0=Q_0$. The map $X\mapsto(D_a^*X D_{a'})_{a,a'}$ identifies $\M$ with $M_3(\mathcal B)$ by completeness of the row, with inverse $(X_{aa'})\mapsto\sum_{a,a'} D_a X_{aa'}D_{a'}^*$.

In this corner write $1$ for $e$ and define
\[
 H_{ab}=\sqrt3\,D_a^* V_b,\qquad W_a=\sqrt3\,D_a^* U_0.
\]
All entries are unitaries in $\mathcal B$ by the pair identities. Also $HH^*=H^*H=3I_3$, and $H_{a0}=H_{0b}=1$. The first of these latter two equations follows from $V_0=e$, the second from $3 P_0Q_bP_0=P_0$. The remaining row and column sums vanish by orthogonality to the first row and column. Thus for $U=H_{11}$ we have
\[
 H=\begin{pmatrix}1&1&1\\1&U&-1-U\\1&-1-U&U\end{pmatrix}.
\]
Unitarity of $-1-U$ forces $U+U^*=-1$. Hence $U^2+U+1=0$, $U^3=1$ and $H_{ab}=U^{ab}$.

Fix $b$ and conjugate by the diagonal unitary with entries $U^{-ab}$. The coordinate projections are unchanged, $Q_b$ becomes the matrix with all entries $1/3$, and $R_0$ has entries $T_aT_{a'}^*/3$ with $T_a=U^{-ab}W_a$. On the coordinate corners the triple equations become
\[
 \sum_{a'\ne a}(T_aT_{a'}^*+T_{a'}T_a^*)=0,\qquad a=0,1,2 .
\]
These say that each pairwise sum of three self-adjoint elements vanishes. Adding two equations and subtracting the third gives each element zero. Thus $T_aT_{a'}^*$ is skew-adjoint when $a\ne a'$.

Set $X=W_1W_0^*$, $Y=W_2W_0^*$ and $Z=W_2W_1^*=YX^*$. At $b=0$ all three are skew-adjoint. At $b=1$ the elements $U^2 X, UY, UZU$ are skew-adjoint, hence
\[
 U^2 X=XU,\qquad UY=YU^2,\qquad UZU=U^2ZU^2 .
\]
Taking the adjoint of the first equality gives $X^*U=U^2X^*$. It follows that $UZ=YU^2 X^*=YX^* U=ZU$. The third equality above now reads $ZU^2=ZU^4=ZU$. Since $Z$ and $U$ are unitaries, this implies $U=1$, contradicting $U^2+U+1=0$.
\end{proof}

\subsection{A uniform score gap}

\begin{theorem}\label{th:gap}
There is an absolute constant $c>0$ such that for every projective ternary triple in a von Neumann algebra with faithful normal tracial state,
\[
 L_P(w)\ge\lambda(w)+c(uv)^2
\]
where $u,v$ are the smaller weights. In particular $\inf_P m(P)>t_0$ for $n=3$.
\end{theorem}
\begin{proof}
If the defects could approach zero, take a sequence of tuples with this property in algebras $(\M_j,\tau_j)$. In the $C^*$-algebra of uniformly bounded sequences form the subspace of sequences with $\|X_j\|_{2,\tau_j}\to0$. It is an ideal by~\eqref{eq:ideal}, closed in operator norm since the tracial norms are bounded by that norm, and proper since the unit has norm one at every index. The quotient is therefore a nonzero unital $C^*$-algebra. The classes of the nine sequences of projections satisfy every exact equation~\eqref{eq:three}, contradicting Lemma~\ref{lem:threeout}. Thus $e(P)$ has a strictly positive absolute lower bound. Apply Theorems~\ref{th:main} and~\ref{th:common}.
\end{proof}

This proof supplies no optimal numerical value for the gap. The uniformity includes matrices of dimensions divisible by three, where the trace discrepancy in~\eqref{eq:rankgap} can vanish identically.

\section{Limits over matrix sizes}\label{sec:ultra}

For the polynomial lower bound on the score, an exact algebraic representation in an arbitrary tracial algebra and a sequence of finite matrix approximations are logically distinct. The next criterion identifies precisely the form of tracial representation captured by matrices. We include a proof of the projection lifting used in the argument.

For dimensions $d_j$ and a free ultrafilter $\omega$ on the positive integers, define
\[
 \mathcal Q_\omega=
 \frac{\{(X_j): X_j\in M_{d_j}(\C),\ \sup_j\|X_j\|<\infty\}}
 {\{(X_j):\lim_\omega\|X_j\|_{2,j}=0\}},
\]
where $\|\cdot\|_{2,j}$ uses normalized trace and the denominator consists of bounded sequences. This is the tracial matrix ultraproduct. The ideal and unitality arguments are the same as for ordinary limits in the previous section. The ultralimit of the matrix traces is a well-defined faithful tracial state, since the squared $2$-norm of a representative has ultralimit zero exactly in the ideal. We use only this quotient description.

\begin{lemma}\label{lem:lift}
Any finite collection of projective measurements in $\mathcal Q_\omega$ lifts to projective measurements at every matrix index, with the same numbers of settings and labels.
\end{lemma}
\begin{proof}
For a single projection choose a uniformly bounded representative and take its self-adjoint part. Call the resulting sequence $X_j$. Since it still represents the projection, $\|X_j^2-X_j\|_{2,j}\to_\omega0$. Spectral calculus gives the same class for $Q_j=\id_{[1/2,\infty)}(X_j)$ because on the real line
\[
 |x-\id_{[1/2,\infty)}(x)|\le 2|x^2-x|.
\]
Indeed for $x<1/2$ one has $|x-1|\ge1/2$, and for $x\ge1/2$ one has $|x|\ge1/2$.

Lift a row successively. After choosing mutually orthogonal projection lifts for the first $a$ letters, let $R_j$ be their complementary projection. Compress any self-adjoint lift of the next letter by $R_j$ on both sides. Its image in the quotient is unchanged by orthogonality there. The same spectral cut now produces a lift supported in $R_j$, since the cut excludes zero. Use the final complement for the last letter. This is a row at every index and the last image is correct by the sum constraint. Apply this procedure separately to each row. Equations between different rows hold modulo the ideal, which is exactly what is needed.
\end{proof}

\begin{theorem}[Matrix approach criterion]\label{th:limit}
Fix $n\ge2$. The following conditions are equivalent for three measurements with $n$ outcomes.
\begin{enumerate}
 \item For some strictly positive $w$ the infimum of $L_P(w)$ over finite matrices is $\lambda(w)$.
 \item There are matrix triples $P^{(j)}$ with $e(P^{(j)})\to0$.
 \item There are matrix triples whose scores converge to $\lambda$ uniformly on the entire simplex.
 \item The infimum over matrix triples of the uniform guarantee $m(P)$ is $t_0$.
 \item There is an exactly unbiased triple in some tracial matrix ultraproduct.
\end{enumerate}
Under any of these conditions there are matrix POVM triples whose generalized and uniform white-noise regions contain the respective model regions and converge to them in Hausdorff distance.
\end{theorem}
\begin{proof}
Theorem~\ref{th:main} gives the second condition from the first. Theorem~\ref{th:repair} gives the third from the second, and the third implies the first by the lower bound in the same weighted score problem. Theorem~\ref{th:common} equates the second and fourth.

Given the second condition, take the classes of the projections in a tracial ultraproduct along a free ultrafilter. The relations hold since the defects vanish already in the ordinary limit. Conversely lift the rows by Lemma~\ref{lem:lift}. Each error has $2$-norm tending to zero along the ultrafilter. The number of equations is finite, so for every positive integer $m$ the set of indices on which the maximum is less than $1/m$ belongs to the ultrafilter. Such a set is infinite, and one may choose an increasing sequence of indices giving the ordinary limit in the second condition. The last assertion follows from applying the same map $A$ of Theorem~\ref{th:repair} to each tuple of this sequence.
\end{proof}

The matrix dimensions may be taken to tend to infinity, by amplifying each tuple by an identity if needed. In contrast, a sequence with bounded dimensions and vanishing defects gives an actual finite matrix solution by taking a subsequence in one dimension and using compactness. The theorem does not infer matrix approximability for an arbitrary tracial representation.

\subsection{A one-sided consequence for physical visibility}

For a POVM tuple $A$ let $v(A)=\max\{t:t\id\in\vbody(A)\}$ and $d(A)=\max\{t:t\id\in\dbody(A)\}$. Compactness gives these maxima. Under the equivalent conditions of Theorem~\ref{th:limit}, the repaired POVM triples satisfy
\[
 v(A_j)\longrightarrow t_0,\qquad
 d(A_j)\longrightarrow\frac{t_0-p}{1-p}.
\]
Indeed the radius along the diagonal of a nonempty compact downward closed set in the cube is the maximum of the minimum coordinate on that set. This functional is Lipschitz for the Hausdorff distance associated with the sup norm. The model diagonal radii follow from Lemma~\ref{lem:strict}. The approximating values are at least the displayed limits, by the inner inclusions.

This provides upper estimates on infima of physical visibilities whenever the matrix approach criterion holds. Identifying such an infimum requires a lower estimate valid for every input of the relevant type. A lower estimate on the tracial score cannot play that role, because score feasibility tests only the tracial pairings of the marginal constraints. The block example in Section~\ref{sec:blocks} illustrates the distinction even when all inputs are projective.

\section{Further questions}

The uniform lower bound for the tracial score was proved by leaving out a single heaviest row. With three rows, the error of the resulting quadratic trial operator is a combination of two pair compressions. In its squared mean only the two alternating fourth moments can fail to be scalar. The trace of their common discrepancy is itself a sum of squares. For four or more rows one would need to control interactions between different reduced words. The simultaneous positive correction still applies, but it yields an error term in the lower score bound. Whether the error can be removed for all $k$ is a separate question.

The factor $(uv)^2$ is sufficient for recovering all the relations. Equality on a proper face has less information, but the best vanishing rate of the lower coefficient as a weight tends to zero is not determined here. The first-order angular perturbation and the block dilution examples fix the powers of the cycle defect at equal weights. Determining the behavior near a face may require a separate analysis of tuples that already obey the pair identities on that face.

Finally, in the three-outcome case the obstruction in Section~\ref{sec:examples} excludes approach to the polynomial benchmark even in arbitrary tracial algebras. The best uniform tracial guarantee is therefore a strictly different optimization problem at this parameter. One can ask for its sharp value and whether its infimum is achieved by a matrix triple. Such a calculation would still leave the question of its relation to exact operator-valued noise constraints.

\end{document}